\pdfoutput=1
\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{newtxtext,newtxmath}
\usepackage{microtype,needspace}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{xurl}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{
  pdftitle={The Dimension Threshold for Parallel Weakly Convex Optimization},
  pdfauthor={Kang Liu},
  pdfkeywords={weakly convex optimization, query complexity, parallel algorithms,
               dimension dependence, Moreau envelope}}
\newcommand{\BIBand}{and}

\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}
\newtheorem{lemma}{Lemma}
\newtheorem{corollary}{Corollary}
\theoremstyle{definition}
\newtheorem{procedure}{Algorithm}
\title{\bfseries The Dimension Threshold for Parallel\\
  Weakly Convex Optimization}
\author{Kang Liu\textsuperscript{1,2}}
\date{%
  \small
  \textsuperscript{1}School of Future Technology, Xi'an Jiaotong University, Xi'an, China\\
  \textsuperscript{2}Centre for Frontier AI Research (CFAR), A*STAR, Singapore\\
  \href{mailto:kanyo@foxmail.com}{\texttt{kanyo@foxmail.com}}}

\begin{document}
\maketitle

\begin{abstract}
In sufficiently high dimensions, the standard subgradient method is optimal up to constant factors in worst-case round complexity for nonsmooth weakly convex optimization, even among randomized parallel algorithms. How large must the dimension be for this optimality to hold? We determine the dependence of this dimension threshold on the target accuracy, the initial objective gap, and the number of parallel queries per round. Consider \(G\)-Lipschitz, \(\rho\)-weakly convex functions, with stationarity measured by the gradient norm of the Moreau envelope. Write \(\kappa=G/\varepsilon\) and \(A=\rho\Delta/\varepsilon^2\), where \(\varepsilon\) is the target accuracy and \(\Delta\) bounds the initial objective gap. As \(A\) increases from a sufficiently large constant to \(\kappa^2\), the subgradient benchmark grows from \(\Theta(\kappa^2)\) to \(\Theta(\kappa^4)\) rounds. We prove that throughout this range, the dimension threshold remains \(\Theta(\kappa^4\log(2P))\) for sufficiently large \(\kappa\) and per-round query budget \(P\). Thus, the initial objective gap can substantially increase the required number of rounds without changing the order of the dimension threshold.
\end{abstract}

\noindent\textbf{Keywords.} weakly convex optimization, query complexity, parallel algorithms, dimension dependence, Moreau envelope.

\section{Introduction}\label{sec:1}

For $\rho>0$, a function $f\colon\mathbb R^d\to\mathbb R$ is $\rho$-weakly convex if
$x\mapsto f(x)+(\rho/2)\|x\|^2$ is convex~\citep{vial1983,davis2019model}, where $\|\cdot\|$ denotes the Euclidean norm.
We study the unconstrained problem $\inf_{x\in\mathbb R^d} f(x)$ when $f$ may be nonsmooth.
The number of parallel query rounds needed to find an approximate stationary point can
depend sharply on the dimension $d$.

\textbf{Problem formulation.} Given $G,\Delta>0$, let $\mathcal F_d(G,\rho,\Delta)$ consist
of all $\rho$-weakly convex functions satisfying
\begin{equation*}
|f(x)-f(y)|\le G\|x-y\|~\text{for all }x,y\in\mathbb R^d,
~~ f(0)-\inf f\le\Delta .
\end{equation*}
Thus $G$ bounds the Lipschitz constant and $\Delta$ bounds the initial objective gap at the
origin. We call $x$ stationary if $0\in\partial f(x)$. For a weakly convex function, the
subdifferential has the representation~\citep[proof of Lemma~2.1]{davis2019model}
\begin{equation*}
\partial f(x)=\partial_{\mathrm{cvx}}\bigl(f+(\rho/2)\|\cdot\|^2\bigr)(x)-\rho x,
\end{equation*}
where $\partial_{\mathrm{cvx}}$ denotes the convex subdifferential. The two agree when $f$ is convex.

\Needspace{6\baselineskip}
For a nonsmooth function, the smallest subgradient norm can stay large arbitrarily close
to a minimizer. For instance, $f(t)=G|t|$ satisfies $|f'(t)|=G$ at every $t\ne0$.
Following Davis and Drusvyatskiy~\citep{davis2018stochastic}, we measure stationarity
using the Moreau envelope~\citep{moreau1965}
\begin{equation*}
f_{1/(2\rho)}(x)=\min_{y\in\mathbb R^d}
\left\{f(y)+\rho\|y-x\|^2\right\}.
\end{equation*}
By weak convexity, the objective is $\rho$-strongly convex in $y$. We denote its unique
minimizer, the proximal point, by $y_\rho(x)$. The envelope is differentiable
everywhere~\citep[Lemma~2.2]{davis2019model}, with
\begin{equation*}
g_\rho(x):=\nabla f_{1/(2\rho)}(x)
=2\rho\bigl(x-y_\rho(x)\bigr)\in\partial f\bigl(y_\rho(x)\bigr).
\end{equation*}
The inclusion follows from the optimality condition at $y_\rho(x)$. In particular,
$g_\rho(x)=0$ exactly at stationary points. For $0<\varepsilon<G$, we call $x$
$\varepsilon$-stationary if $\|g_\rho(x)\|\le\varepsilon$. In this case, $y_\rho(x)$ lies within
$\varepsilon/(2\rho)$ of $x$ and has a subgradient of norm at most $\varepsilon$.
For $f(t)=G|t|$, we have $y_\rho(t)=0$ and $g_\rho(t)=2\rho t$ whenever $|t|\le G/(2\rho)$.

\textbf{Parallel queries.} The algorithm knows $G,\rho,\Delta$ and accesses the unknown
$f\in\mathcal F_d(G,\rho,\Delta)$ through queries. A query at $x$ returns the exact value
$f(x)$ and the complete subdifferential $\partial f(x)$, as in
\citet{li2026} and \citet{liu2026}. Fix an integer $P\ge1$. In each
round, the algorithm chooses up to $P$ query points simultaneously using its private random
seed and the responses from earlier rounds.\footnote{The query, stopping, and output rules
are jointly measurable in the seed and the finite history of responses. We equip the space
of nonempty compact convex sets with the Borel $\sigma$-algebra induced by the Hausdorff
metric.}
Queries and the output may lie anywhere in $\mathbb R^d$, and the output need not have
been queried. We impose no separate limit on the total number of queries.

For a required success probability $p\in(1/2,1)$, let $T_p(d,P)$ be the least integer $T$ for which
a randomized algorithm uses at most $T$ rounds on every run and returns $\widehat x$ satisfying
\begin{equation*}
\mathbb P\!\left\{\|g_\rho(\widehat x)\|\le\varepsilon\right\}\ge p
~~\text{for every } f\in\mathcal F_d(G,\rho,\Delta).
\end{equation*}
The probability is over the algorithm's random seed. We suppress the dependence of $T_p$
on $G,\rho,\Delta,\varepsilon$.

\textbf{Dimension threshold.} Fix $G,\rho,\Delta$ and $p$. Liu~\citep[Theorems~1 and~2]{liu2026}
showed that in one dimension a search using only function values finds an
$\varepsilon$-stationary point in $O(\log(1/\varepsilon))$ rounds. For any fixed $k>0$,
Liu also showed that in sufficiently high dimension $d$, even randomized algorithms with
$d^k$ queries per round need $\Omega(\varepsilon^{-4})$ rounds in the worst case.
This matches the standard subgradient method~\citep{davis2018stochastic}. How large must $d$ be for this lower
bound to hold~\citep[Section~6]{liu2026}?

To track the effects of both accuracy and the initial gap, set $\kappa=G/\varepsilon$ and
$A=\rho\Delta/\varepsilon^2$. The change of scale $\tilde f(u)=(\rho/\varepsilon^2)f(\varepsilon u/\rho)$ maps
$\mathcal F_d(G,\rho,\Delta)$ onto $\mathcal F_d(\kappa,1,A)$. For $x=\varepsilon u/\rho$,
a change of variables gives
\begin{equation*}
\partial\tilde f(u)=\varepsilon^{-1}\partial f(x),~~
\nabla\tilde f_{1/2}(u)=\varepsilon^{-1}g_\rho(x).
\end{equation*}
Thus the target accuracy becomes $1$, and each query at either scale can be simulated by
one query at the other. We keep the original scale and express the bounds in terms of
$\kappa$ and $A$.

For $A\ge1$ and fixed $p$, the subgradient method uses $O(A\kappa^2)$ serial
queries~\citep[Corollary~2.2]{davis2018stochastic}, where $A\kappa^2=\rho\Delta G^2/\varepsilon^4$.
We seek the smallest dimension in which every parallel algorithm requires more than a fixed
fraction of $A\kappa^2$ rounds in the worst case. For a sufficiently small constant $c>0$,
define
\begin{equation*}
d_*(\kappa,A,P)=\min\left\{d\ge1:T_p(d,P)>\lfloor cA\kappa^2\rfloor\right\},
~~ \min\varnothing=+\infty .
\end{equation*}
Our goal is to determine the sharp order of $d_*$ as a function of $\kappa,A,P$ for fixed
$c,p$. Extending $f$ to ignore extra coordinates preserves the stationarity measure and allows each query
to be simulated in the original dimension. Thus $T_p(d,P)$ is nondecreasing in $d$ for fixed
$P$. An algorithm that meets the round budget in dimension $d$ shows that $d<d_*$.
Hard instances that force more rounds show that $d_*\le d$. Subscripts in asymptotic
notation indicate the parameters on which the implicit constants depend.

\textbf{Main result.} For sufficiently large $\kappa,A$ with $A\le\kappa^2$,
the construction of Liu~\citep[Proposition~4 and Section~4.4]{liu2026} gives a sufficient dimension of $O(A\kappa^6\log(P\kappa))$.
We show that the order of $d_*$ is independent of $A$ in this range.

\begin{theorem}\label{thm:1}
There exist absolute constants $A_0,c_*>0$ with the following property. Fix $0<c\le c_*$ and
$p\in(1/2,1)$. There exist $\kappa_0,P_0$ depending only on $c,p$ such that for all
$\kappa\ge\kappa_0$, integers $P\ge P_0$, and $A_0\le A\le\kappa^2$,
\begin{equation*}
d_*(\kappa,A,P)=\Theta_{c,p}\!\left(\kappa^4\log(2P)\right).
\end{equation*}
\end{theorem}

For example, fix $\beta>0$ and take $P=\lceil\kappa^\beta\rceil$. As $A$ increases from
$A_0$ to $\kappa^2$, the benchmark grows from $\Theta(\kappa^2)$ to $\Theta(\kappa^4)$
rounds, while $d_*$ remains $\Theta_{c,p,\beta}(\kappa^4\log\kappa)$.
For $P=\lfloor d^k\rfloor$ with fixed $k>0$, Theorem~\ref{thm:1} gives
$d_*(\kappa,A,P)\asymp_{c,p,k}\kappa^4\log d$ at each sufficiently large $d$.
Since $d/\log d$ is eventually increasing, the transition again occurs at
$d\asymp_{c,p,k}\kappa^4\log\kappa$.

\textbf{Proof idea.} In Section~\ref{sec:3}, proximal regularization reduces the search for an
approximate stationary point to $O_p(A)$ local convex problems. For each problem, we apply
Gaussian smoothing to a convex extension of the objective~\citep[Section~2.1]{peng2026}.
Within each round, we reweight successive responses from a single batch to estimate gradients
at adaptively chosen points~\citep{carmon2023}. With a larger batch we can estimate gradients
farther from the sampling center. The dimension-dependent term in the round bound, of order
$A\kappa(d/\log P)^{1/4}$, reaches the serial benchmark at $d\asymp\kappa^4\log P$.

To match this bound, we construct hard instances in the same dimension that force the
number of rounds to grow linearly with $A$.
For sufficiently large $A$, we link $M=\Theta(A)$ stages, each with $N=\Theta(\kappa^2)$
hidden directions (Section~\ref{sec:4}). At each stage, an auxiliary variable records progress
along a separate direction. The shared search point can then move to the next group
without retaining its earlier projections. At any approximate stationary point, the last
auxiliary variable must have a sufficiently large projection onto its progress direction.

For $A\le\kappa^2$, the $MN$ orthogonal directions fit in $O(N^2)$ dimensions. The challenge
is to keep the last progress direction hidden for $\Omega(MN)$ rounds. In Section~\ref{sec:5},
we arrange the directions in layers and bound the total number of layers needed to reproduce
the responses over a segment of rounds. Allowing individual rounds to use several layers
reduces the logarithmic factor from $\log(PN)$ in a direct union bound to $\log(2P)$.
The shared search space requires $O(N^2\log(2P))$ coordinates. We choose $M\le N$, so the
$O(MN\log(2P))$ additional coordinates for the auxiliary variables leave this order unchanged.

\section{Related work}\label{sec:2}

\textbf{From query counts to query rounds.} Recall that $\kappa=G/\varepsilon$ and
$A=\rho\Delta/\varepsilon^2$. For $A\ge1$, we apply Markov's inequality to the expectation bound
of Davis and Drusvyatskiy~\citep[Corollary~2.2]{davis2018stochastic}. With fixed success probability, the
subgradient method then needs only $O(A\kappa^2)$ serial queries to reduce the norm of the Moreau
envelope gradient to at most $\varepsilon$. Li and Pan~\citep[Theorem~3.1]{li2026} proved a
matching randomized first-order query lower bound for an oracle that returns exact function
values and complete subdifferentials. Their result covers sufficiently large $\kappa,A$ with
$A\le\kappa^2$. With at most $P$ queries per round, $R$ rounds can be simulated by at most $PR$
serial queries. The serial lower bound therefore gives only $R=\Omega(A\kappa^2/P)$.

Liu~\citep[Theorem~1]{liu2026} showed that randomized parallel algorithms still need $\Omega(A\kappa^2)$
rounds in sufficiently high dimension. In the parameter range above, the construction embeds
$M=\Theta(A)$ groups of $N=\Theta(\kappa^2)$ directions each in a common space. A radial branch
determines the response outside a ball of radius $73\sqrt{M/N}$. With high probability, every query inside the ball
has absolute projection at most $1/(8N^2)$ onto each direction still hidden at that round.
The squared ratio
of the radius to this projection threshold is $\Theta(MN^3)$. After accounting for all queries
and directions, Liu~\citep[Proposition~4 and Section~4.4]{liu2026} obtains the sufficient
dimension
\begin{equation*}
O\!\left(MN^3\log(PN)\right)=O\!\left(A\kappa^6\log(P\kappa)\right).
\end{equation*}
Our sufficient dimension $O(\kappa^4\log(2P))$ is independent of $A$. The power of $\kappa$ drops
from $6$ to $4$, and $\kappa$ no longer appears in the logarithm. The last improvement is
especially pronounced for small batches. For $A=\kappa^2$ and $P=\lceil\log\kappa\rceil$,
\citet{liu2026} gives a sufficient dimension of $O(\kappa^8\log\kappa)$, whereas the dimension
threshold we obtain is $\Theta_{c,p}(\kappa^4\log\log\kappa)$.

For larger initial objective gaps, Liu and Wu~\citep[Theorems~1 and~2]{liuwu2026} obtained matching round bounds in
high dimension for $\kappa^2\le A\le\kappa^2\exp(c_1\kappa^2)$, where $c_1>0$ is an absolute
constant. They also showed that in fixed dimension, a search using function values can reduce the
dependence on $A$ to a power of its logarithm.

\textbf{Limiting what one round reveals.} Nemirovski~\citep{nemirovski1994} studied how
parallel access to a first-order oracle affects the complexity of nonsmooth convex minimization.
One approach to randomized lower bounds limits progress by bounding how many unknown
directions a batch of queries can detect~\citep{balkanski2018,bubeck2019,diakonikolas2020}. Nie, Shyam, and Bullins~\citep[Theorem~18 and
Lemmas~30--31]{nie2026} constrained the slopes of a hard function on a bounded query domain. Under
suitable projection bounds, removing the unknown directions leaves the function unchanged in a
neighborhood of the query point. Peng and Wu~\citep[Sections~9.2--9.3]{peng2026} used the residual after
orthogonal projection to compare branches. Their model allows queries outside the ball and gives
access to all function values near each query point. The output must lie in the ball and have
sufficiently small objective error.

In our setting, the output may lie anywhere in the space, and a point with a function value far
above the minimum may be stationary. In our multistage construction, every approximate
stationary point must have a sufficiently large projection onto a particular unknown direction.
To limit what the algorithm learns about this direction early on, our slope constraints bound the
total projection onto each prefix of each group. This allows individual projections to be large.

\textbf{Parallel algorithms for convex optimization on a ball.} At a center $x$, our local
problem is to minimize $f(x+v)+\rho\|v\|^2$ over $\|v\|\le\varepsilon/(4\rho)$. This
objective is convex and has Lipschitz constant at most $G+\varepsilon/2$ on the ball.
For fixed $p$, we need an expected objective error of order $\varepsilon^2/\rho$.
Normalizing the radius and Lipschitz bound to $1$ divides this error by
$(G+\varepsilon/2)\varepsilon/(4\rho)$, giving a target error $e\asymp1/\kappa$.

Consider a $1$-Lipschitz convex function on the Euclidean unit ball. With $(2d/e)^a$ queries per
round for a sufficiently large fixed constant $a$, one of the round bounds of Peng and
Wu~\citep[Theorem~A]{peng2026} is
\begin{equation*}
O\!\left(\left(\frac{d}{e^2\log(2d)}\right)^{1/3}\right).
\end{equation*}
For $e\asymp1/\kappa$ and $d\asymp\kappa^4\log\kappa$, this bound becomes $O(\kappa^2)$, matching
the order of their lower bound in Theorem~B.

A budget of $\lceil\log\kappa\rceil$ queries per round rules out batches of this size.
Under the same normalization, Duchi, Bartlett, and
Wainwright~\citep[Corollary~2.4]{duchi2012} used Gaussian smoothing to obtain an expected error
bound of $O(d^{1/4}/T+1/\sqrt{Tm})$ after $T$ rounds with $m$ samples per round. Carmon et
al.~\citep[Algorithm~1]{carmon2023} make parallel queries at the start of each round and then
reweight independent samples sequentially to estimate gradients away from the sampling center.
Jambulapati, Sidford, and Tian~\citep{jambulapati2024} further studied parallel computational
depth.

Peng and Wu~\citep[Section~10.1]{peng2026} used a polynomial-size batch to estimate the smoothed
function and its gradient uniformly over a neighborhood. Following the sequential approach
of \citet{carmon2023}, we estimate gradients only at the points actually visited. We combine the
estimates within each round to accelerate the updates across rounds. This lets us choose the
estimation radius according to the given budget $P$.

\section{Parallel algorithms}\label{sec:3}

To bound $d_*$ from below, we study parallel speedups in low dimensions under two query
budgets. Both limit the algorithm to $P$ queries per round. The first also keeps the total
query count within a constant factor of the serial benchmark.

Recall that $g_\rho(x)=\nabla f_{1/(2\rho)}(x)$, $\kappa=G/\varepsilon$, and
$A=\rho\Delta/\varepsilon^2$. We write $R$ for the number of query rounds and $Q$ for the
total number of queries. Throughout, $\log$ denotes the natural logarithm.

\begin{theorem}[Parallel query upper bounds]\label{thm:2}
Fix $p\in(1/2,1)$. For any $A>0$, $\kappa>1$, and integer $d\ge1$, each of the following two
guarantees is achievable by a randomized algorithm. For every $f\in\mathcal F_d(G,\rho,\Delta)$,
the algorithm returns $\widehat x$ satisfying
$\mathbb P\{\|g_\rho(\widehat x)\|\le\varepsilon\}\ge p$. The query bounds hold on every run, and
the constant $C_p$ depends only on $p$.

For any integer $P\ge1$, we can simultaneously guarantee
\begin{equation}\label{eq:3.1}
\begin{aligned}
R&\le C_p(1+A)\min\left\{\kappa^2,\ \kappa d^{1/4}+\frac{\kappa^2}{P}\right\},\\
Q&\le C_p(1+A)\kappa^2 .
\end{aligned}
\end{equation}
If only the number of queries per round is limited, then for any integer $P\ge2$ we can guarantee
\begin{equation}\label{eq:3.2}
R\le C_p(1+A)\left[
1+\kappa\left(\frac d{\log P}\right)^{1/4}
+\frac{\kappa^2}{P^{3/4}}\right].
\end{equation}
\end{theorem}

The local reduction and convex extension below also give \eqref{eq:3.1} up to constant
factors by choosing between Gaussian smoothing~\citep[Corollary~2.4]{duchi2012} and
the serial projected subgradient method~\citep[Theorem~3.2]{bubeck2015}.
The bound in \eqref{eq:3.2} allows more queries and replaces $d$ by $d/\log P$ in the
dimension-dependent term. Again take $A=\kappa^2$ and $P=\lceil\log\kappa\rceil$. When
$d=\lceil\kappa^4\rceil$, the bound on the number of rounds in \eqref{eq:3.1} is still of order
$\kappa^4$, whereas \eqref{eq:3.2} reduces it to $O_p(\kappa^4/(\log\log\kappa)^{1/4})$.

Comparing \eqref{eq:3.2} with the number of rounds $\lfloor cA\kappa^2\rfloor$ in the definition
of the dimension threshold gives the following result.

\begin{corollary}[Lower bound on the dimension threshold]\label{cor:1}
Fix $c>0$ and $p\in(1/2,1)$. For all sufficiently large $\kappa$ and $P$ and all $A\ge1$, we have
\begin{equation*}
d_*(\kappa,A,P)=\Omega_{c,p}\!\left(\kappa^4\log(2P)\right).
\end{equation*}
\end{corollary}

\begin{proof}
If $d_*=+\infty$, the result is immediate. Otherwise, take $d=d_*$, so that
$T_p(d,P)>\lfloor cA\kappa^2\rfloor$. Since the number of rounds is an integer, the right-hand
side of \eqref{eq:3.2} must exceed $cA\kappa^2$. Using $1+A\le2A$, we obtain
\begin{equation*}
c<2C_p\left[
\frac1{\kappa^2}+
\left(\frac{d}{\kappa^4\log P}\right)^{1/4}
+P^{-3/4}\right].
\end{equation*}
Take $\kappa$ and $P$ large enough that $\kappa^{-2}+P^{-3/4}\le c/(4C_p)$. Then
$d>(c/(4C_p))^4\kappa^4\log P$. The result follows from $\log(2P)\le2\log P$.
\end{proof}

For $A\ge1$ and $d=o(\kappa^4\log P)$, \eqref{eq:3.2} gives $R/(A\kappa^2)\le 2C_pP^{-3/4}+o(1)$.
As $\kappa,P\to\infty$, this ratio tends to zero. For fixed and sufficiently large $P$, this
bound gives a constant-factor improvement.

\subsection{Accuracy required for the local convex problem}\label{sec:3.1}

As in the inexact proximal point method of Davis and Grimmer~\citep[Algorithm~2]{davisgrimmer2019},
we solve a sequence of proximal problems and return a uniformly sampled iterate.
Here we restrict each problem to a small ball. Whenever $\|g_\rho(x)\|>\varepsilon$, solving the local proximal problem
to sufficient accuracy guarantees an expected decrease in $f$.

At the current point $x$, consider a displacement $v$ and let
\begin{equation*}
q_x(v)=f(x+v)+\rho\|v\|^2,~~
S=\frac{\varepsilon}{4\rho},~~ C=B(0,S),~~
m_x=\min_{v\in C}q_x(v),
\end{equation*}
where $B(x,r)$ denotes the closed Euclidean ball of radius $r$ centered at $x$.
The function $q_x$ is the $\rho$-strongly convex objective in the Moreau envelope written
in displacement coordinates. Its unconstrained minimizer is $v_*=y_\rho(x)-x$, so
$g_\rho(x)=-2\rho v_*$. The algorithm only needs to minimize $q_x$ approximately on $C$.

If $\|g_\rho(x)\|>\varepsilon$, then $\|v_*\|>2S$. In this case, moving in the direction of $v_*$
to the boundary of the ball gives sufficient decrease. Indeed, applying convexity on the segment
between $0$ and $v_*$ and then strong convexity at $v_*$ gives
\begin{equation*}
q_x(0)-m_x
\ge \frac{S}{\|v_*\|}\bigl(q_x(0)-q_x(v_*)\bigr)
\ge\frac{\rho S\|v_*\|}{2}
>\frac{\varepsilon^2}{16\rho}=:h_0 .
\end{equation*}
If $x$ already meets the stationarity tolerance, we still have $q_x(0)-m_x\ge0$. Thus, if the
expected error in solving the local problem is at most a small constant multiple of $h_0$, the
cumulative decrease bounds the expected number of iterates that fail to meet the tolerance.

Specifically, let $\delta=1-p$ and take
\begin{equation*}
\eta=\frac{\delta h_0}{2}=\frac{\delta\varepsilon^2}{32\rho},
~~
J=\left\lceil\frac{2\Delta}{\delta h_0}\right\rceil
=\left\lceil\frac{32A}{\delta}\right\rceil .
\end{equation*}
Start at $x_0=0$. For $k=0,\ldots,J-1$, denote the history that generated $x_k$ by
$\mathcal H_k$. Given this history, use fresh samples to find $v_k\in C$ such that
\begin{equation}\label{eq:3.3}
\mathbb E[q_{x_k}(v_k)\mid\mathcal H_k]\le m_{x_k}+\eta,
~~ x_{k+1}=x_k+v_k .
\end{equation}
Finally, draw $I\in\{0,\ldots,J-1\}$ independently and uniformly and return $x_I$.

Since $f(x_{k+1})\le q_{x_k}(v_k)$, each update satisfies
\begin{equation*}
f(x_k)-\mathbb E[f(x_{k+1})\mid\mathcal H_k]
\ge h_0\,\mathbf 1_{\{\|g_\rho(x_k)\|>\varepsilon\}}-\eta .
\end{equation*}
Taking expectations and summing gives
\begin{equation*}
\mathbb P\{\|g_\rho(x_I)\|>\varepsilon\}
\le\frac{\Delta}{Jh_0}+\frac{\eta}{h_0}\le\delta .
\end{equation*}
This random output rule uses only the conditional expected error bound in \eqref{eq:3.3}. It
requires no computation of the envelope gradient or $m_{x_k}$. The initial objective gap affects
only the number $J$ of local problems. In what follows, we fix a center $x$ and condition all
expectations on the history that generated it.

\subsection{Estimating gradients at multiple points with one batch of queries}\label{sec:3.2}

A query at $x+v$ gives both $q_x(v)$ and $\partial q_x(v)=\partial f(x+v)+2\rho v$.
Since $f$ is $G$-Lipschitz, every subgradient of $q_x$ on $C$ has norm at most
$G+2\rho S$. We want to use one batch of Gaussian samples to estimate gradients at
several points. The samples can fall outside $C$, where this bound need not hold.
We therefore extend $q_x$ from $C$ to a convex Lipschitz function on the whole space.
Each sample outside $C$ then requires just one query in the ball.
We use the ball version of the perspective extension in \citet[Section~2.1]{peng2026}.
For a related extension on a smaller copy of a convex body, see
\citet[Lemma~4 and Remark~5]{fokkema2024}.

\begin{lemma}[Convex extension]\label{lem:1}
Let $L=G+2\rho S$, $B_0=2LS$, $t(v)=\max\{1,\|v\|/S\}$, and $\pi(v)=v/t(v)$. Define
\begin{equation}\label{eq:3.4}
F(v)=q_x(0)-B_0+t(v)\bigl(q_x(\pi(v))-q_x(0)+B_0\bigr).
\end{equation}
Then $F$ is convex and $H$-Lipschitz, where $H=5L$. On $C$ it agrees with $q_x$, and it satisfies
\begin{equation*}
q_x(\pi(v))\le F(v),~~ \min_{\mathbb R^d}F=m_x.
\end{equation*}
Once $f(x)$ is known, set $w=\pi(v)$. A single query at $x+w$ suffices to compute $F(v)$ and a
subgradient. Specifically, add the minimum-norm element of $\partial f(x+w)$ to $2\rho w$ to
obtain $b$. Let $a(w,b)=q_x(w)-q_x(0)+B_0-\langle b,w\rangle$. We can then take
\begin{equation*}
g_F(v)=b+a(w,b)\zeta(v),~~
\zeta(v)=\begin{cases}
0,&\|v\|\le S,\\
v/(S\|v\|),&\|v\|>S .
\end{cases}
\end{equation*}
\end{lemma}

See Appendix~\ref{app:A} for the proof.

By Lemma~\ref{lem:1}, if $\mathbb E F(y)\le m_x+\eta$, then $v=\pi(y)$ meets the accuracy
requirement in \eqref{eq:3.3}. Let
\begin{equation*}
D=\frac{HS}{\eta}=\frac{40(\kappa+1/2)}{\delta},~~
\sigma=\frac{\eta}{8H\sqrt d},~~
h(v)=\mathbb E F(v+\sigma Z),~ Z\sim\mathcal N(0,I_d).
\end{equation*}
By Jensen's inequality and Lipschitz continuity,
\begin{equation*}
F(v)\le h(v)\le F(v)+H\sigma\sqrt d=F(v)+\eta/8 .
\end{equation*}
By Rademacher's theorem~\citep[Section~5.8.3]{evans2010}, $F$ is differentiable almost
everywhere. Its difference quotients in unit directions are bounded by $H$, so
$\nabla h(v)=\mathbb E g_F(v+\sigma Z)$ and hence $\|\nabla h(v)\|\le H$.

At the start of a round, choose a sampling center $v$ and independently draw
$\xi_i=v+\sigma Z_i$, $i=1,\ldots,m$, where $m\le P$ and the vectors $Z_i$ are standard Gaussian.
Submit all query points $x+\pi(\xi_i)$ simultaneously. Simply averaging $g_F(\xi_i)$ gives an
unbiased estimate of $\nabla h(v)$ with variance at most $H^2/m$~\citep[Lemma~E.3]{duchi2012}. We process
the samples sequentially as in Algorithm~1 of \citet{carmon2023} so that we can adjust the
gradient estimation points as we read the responses.

Let $\varphi_\sigma$ denote the density of $\mathcal N(0,\sigma^2 I_d)$. Before reading sample
$i$, use the history before the round and the first $i-1$ samples and their responses to select a
point $w_i$. We use the reweighted stochastic query estimator of
Carmon et al.~\citep[Definition~2]{carmon2023},
\begin{equation}\label{eq:3.5}
G_i=\frac{\varphi_\sigma(\xi_i-w_i)}
          {\varphi_\sigma(\xi_i-v)}\,g_F(\xi_i).
\end{equation}
Let $\mathbb E_{i-1}$ denote conditional expectation given the history before the round and the
first $i-1$ samples and their responses. Given this information, $w_i$ is fixed and $Z_i$ still
has the standard Gaussian distribution. A change of measure gives
\begin{equation}\label{eq:3.6}
\mathbb E_{i-1}G_i=\nabla h(w_i),~~
\mathbb E_{i-1}\|G_i\|^2
\le H^2\exp\!\left(\frac{\|w_i-v\|^2}{\sigma^2}\right).
\end{equation}
The second bound uses the second moment of the density ratio. Specifically, let
$a=(w_i-v)/\sigma$. The density ratio is $\exp(\langle a,Z_i\rangle-\|a\|^2/2)$, and its
conditional second moment is $\exp(\|a\|^2)$.

Introduce a shift parameter $s>0$. If $\|w_i-v\|\le\sigma\sqrt{s}/2$, then the conditional second
moment of the gradient estimator is bounded by $V=H^2e^{s/4}$. For $s=1$, $V$ is of the same
order as $H^2$. For $P\ge2$, taking $s=\log P$ gives an estimation radius of
$\sigma\sqrt{\log P}/2$ and $V/P=H^2P^{-3/4}$. To make use of this shift radius, we need the
error in the weighted average of the estimates within a round to decrease with the sample size.

\subsection{Updates within a batch and acceleration across rounds}\label{sec:3.3}

In round $j$, we take weighted averages of the points at which we estimate gradients and of the
corresponding gradient estimates to obtain $y_j$ and $g_j$, respectively. Since the estimates are
taken at different points, we generally cannot treat $g_j$ as an unbiased estimate of
$\nabla h(y_j)$. We therefore use $g_j$ directly to bound the expected objective error at $y_j$.

To accelerate across rounds, we use a linear coupling argument as in
\citet[Section~4]{allenzhu2017}. We update an auxiliary point by $z_j=\Pi_C(z_{j-1}-a_jg_j)$,
where $\Pi_C$ denotes Euclidean projection and $a_j>0$. For any comparison point $u\in C$, expanding $\|z_{j-1}-a_jg_j-u\|^2$
gives a positive term $a_j^2\|g_j\|^2$. To offset this term, we regularize the updates within
each batch by adding a quadratic term about the sampling center $v$. For $\lambda>0$, minimizing
$\langle g_j,w-v\rangle+\lambda\|w-v\|^2/2$ over $w$ gives exactly $-\|g_j\|^2/(2\lambda)$.

To limit the variance of the estimates, we also project the updates within a batch onto $B(v,r)$.
With $r=H/\lambda$, this ball contains the minimizer of $h(w)+\lambda\|w-v\|^2/2$ because the
minimizer satisfies $\lambda\|w-v\|=\|\nabla h(w)\|\le H$. However, the norm of the sample
average $g_j$ may exceed $H$, so we must also bound the error due to the ball constraint.

Suppose we solve the local problem in $T$ rounds of batched queries, with $m$ samples per round.
Apart from the smoothing bias, the initial distance and the estimation error within a batch
contribute terms of order $\lambda S^2/T^2$ and $TV/(\lambda m)$, respectively, to the final
error bound. To control the first term, take $\lambda\asymp T^2\eta/S^2$. With this choice,
taking $mT$ at least a sufficiently large constant multiple of $D^2e^{s/4}$ also controls the
second term. Combining this condition with the shift constraint
$r\le\sigma\sqrt{s}/2$ and the batch size constraint $m\le P$ gives the following choice of
parameters.

\Needspace{22\baselineskip}
\begin{procedure}[Parallel solution of the local convex problem]\label{alg:1}
The inputs are a center $x$, an error tolerance $\eta$, a limit of $P$ queries per round, and a
shift parameter $s>0$. First query $f(x)$ and construct $F$ as in \eqref{eq:3.4}. Take
\begin{equation}\label{eq:3.7}
\begin{aligned}
T&=\left\lceil 12D(d/s)^{1/4}+\frac{160D^2e^{s/4}}{P}\right\rceil,
& m&=\left\lceil\frac{160D^2e^{s/4}}{T}\right\rceil,\\
\lambda&=\frac{T^2\eta}{8S^2},
& r&=\frac{H}{\lambda}.
\end{aligned}
\end{equation}
Initialize $y_0=z_0=0$ and $\omega_0=0$. For $j=1,\ldots,T$, perform the following three steps in
order.

\begin{enumerate}
\item \textbf{Parallel queries.} Let $a_j=j/(2\lambda)$ and $\omega_j=\omega_{j-1}+a_j$, and set
\begin{equation*}
v=\frac{\omega_{j-1}y_{j-1}+a_j z_{j-1}}{\omega_j}.
\end{equation*}
Independently draw $\xi_i\sim\mathcal N(v,\sigma^2 I_d)$, $1\le i\le m$, and query all
$x+\pi(\xi_i)$ simultaneously.

\item \textbf{Updates within a batch.} Set $w_1=v$. For $i=1,\ldots,m$, compute $G_i$ using
\eqref{eq:3.5} and set
\begin{equation*}
b_i=G_i+\lambda(w_i-v),~~
w_{i+1}=\Pi_{B(v,r)}\left(w_i-\frac{2b_i}{\lambda(i+1)}\right).
\end{equation*}

\item \textbf{Update across rounds.} Set $\beta_i=2i/[m(m+1)]$ and compute
\begin{equation*}
y_j=\sum_{i=1}^m\beta_i w_i,~~
g_j=\sum_{i=1}^m\beta_i G_i,~~
z_j=\Pi_C(z_{j-1}-a_jg_j).
\end{equation*}
\end{enumerate}
Return the displacement $\pi(y_T)$.
\end{procedure}

Since $r/\sigma=64D^2\sqrt d/T^2$, the shift constraint is equivalent to
$T^2\ge128D^2\sqrt{d/s}$. This explains the fourth root in \eqref{eq:3.7}. The second term in $T$
ensures that $m\le P$, and the coefficient $160$ leaves room for the estimation error within a
batch. Including the query at the center, the algorithm uses $1+T$ rounds and $1+mT$ queries in
total.

Within a batch, the algorithm reads the samples and responses already obtained in the current
round one by one. The updates require no additional queries. The inner step sizes and
weights $\beta_i$ follow the projected subgradient scheme of
Lacoste-Julien, Schmidt, and Bach~\citep[Section~3.2]{lacoste2012}.
The two averages satisfy the following comparison inequality.

\begin{lemma}[Single-round comparison]\label{lem:2}
Given the history before the round, let $v$ denote the sampling center for this round and $y,g$
the two averages returned. For any $u\in\mathbb R^d$ fixed before the round,
\begin{equation}\label{eq:3.8}
\mathbb E[h(y)-h(u)]\le
\mathbb E\left[\langle g,v-u\rangle-\frac{\|g\|^2}{2\lambda}\right]
+\frac{9V}{\lambda m},~~ V=H^2e^{s/4}.
\end{equation}
All expectations here are conditional on the history before the round.
\end{lemma}

\begin{proof}
The $i$th update is a projected gradient step for the quadratic function
\begin{equation*}
\ell_i(w)=\langle G_i,w-v\rangle+\frac{\lambda}{2}\|w-v\|^2,
\end{equation*}
so $b_i=\nabla\ell_i(w_i)$. By the nonexpansiveness of projection and the strong convexity of
$\ell_i$, for every sample path and every $w\in B(v,r)$,
\begin{equation*}
\begin{aligned}
i\bigl(\ell_i(w_i)-\ell_i(w)\bigr)
&\le \frac{\lambda}{4}\bigl[i(i-1)\|w_i-w\|^2
-i(i+1)\|w_{i+1}-w\|^2\bigr]\\
&~+\frac{i\|b_i\|^2}{\lambda(i+1)} .
\end{aligned}
\end{equation*}
When we sum over the updates, the distance terms telescope. Dividing by $m(m+1)/2$ gives
\begin{equation*}
\sum_i\beta_i\ell_i(w_i)
\le\sum_i\beta_i\ell_i(w)+
\underbrace{\frac{2}{\lambda m(m+1)}
\sum_i\frac{i}{i+1}\|b_i\|^2}_{\mathcal E}.
\end{equation*}
By $\lambda r=H$ and \eqref{eq:3.6}, $\mathbb E\|b_i\|^2\le4V$, so
$\mathbb E\mathcal E\le8V/(\lambda m)$.

The displayed inequality holds simultaneously for all $w$ in the ball. We can therefore minimize
the right-hand side after observing the entire batch. Completing the square shows that the
unconstrained minimizer of $\sum_i\beta_i\ell_i(w)$ is $v-g/\lambda$. Since $r=H/\lambda$, its
distance to the ball $B(v,r)$ is $(\|g\|-H)_+/\lambda$, where $a_+=\max\{a,0\}$. Thus
\begin{equation*}
\min_{w\in B(v,r)}\sum_i\beta_i\ell_i(w)
=-\frac{\|g\|^2}{2\lambda}
+\frac{(\|g\|-H)_+^2}{2\lambda}.
\end{equation*}
To bound the second term, which arises from the ball constraint, let
$\bar g=\sum_i\beta_i\nabla h(w_i)$. Since $\|\bar g\|\le H$, we have
$(\|g\|-H)_+\le\|g-\bar g\|$. By \eqref{eq:3.6}, the differences $G_i-\nabla h(w_i)$ form a
martingale difference sequence in the order in which the samples are read. Orthogonality of
martingale differences gives
\begin{equation*}
\begin{aligned}
\mathbb E(\|g\|-H)_+^2
&\le\mathbb E\|g-\bar g\|^2\\
&=\sum_i\beta_i^2\,\mathbb E\|G_i-\nabla h(w_i)\|^2\\
&\le V\sum_i\beta_i^2\le\frac{2V}{m}.
\end{aligned}
\end{equation*}
Thus the expected correction is at most $V/(\lambda m)$.

Both $u$ and $w_i$ are fixed before we read sample $i$. By convexity and conditional
unbiasedness,
\begin{equation*}
\begin{aligned}
\mathbb E[h(y)-h(u)]
&\le\mathbb E\sum_i\beta_i\langle G_i,w_i-u\rangle\\
&\le\mathbb E\left[\langle g,v-u\rangle+\sum_i\beta_i\ell_i(w_i)\right].
\end{aligned}
\end{equation*}
The second inequality uses the decomposition $w_i-u=(v-u)+(w_i-v)$ and the bound
$\langle G_i,w_i-v\rangle\le\ell_i(w_i)$. Substituting the minimum over the ball and combining
the correction due to the ball constraint with $\mathbb E\mathcal E$ gives \eqref{eq:3.8}.
\end{proof}

\begin{proposition}[Local error]\label{prop:1}
The displacement returned by Algorithm~\ref{alg:1} satisfies
$\mathbb E q_x(\pi(y_T))\le m_x+\eta$.
\end{proposition}

\begin{proof}
Fix $u\in\arg\min_C F$ before solving the local problem. By Lemma~\ref{lem:1},
$F(u)=m_x=\min_{\mathbb R^d}F$. Since $u\in C$, projecting the auxiliary point onto $C$ cannot
increase its distance to this global minimizer. Thus
\begin{equation*}
\|z_j-u\|\le\|z_{j-1}-a_jg_j-u\|.
\end{equation*}
In round $j$, apply \eqref{eq:3.8} to $y_{j-1}$ and $u$ separately. Multiply the resulting
inequalities by $\omega_{j-1}$ and $a_j$, respectively, and add them. By the definition of the
sampling center, the two inner products on the right sum to $a_j\langle g_j,z_{j-1}-u\rangle$.
Squaring both sides of the projection inequality above and expanding gives
\begin{equation*}
a_j\langle g_j,z_{j-1}-u\rangle
\le \frac{\|z_{j-1}-u\|^2-\|z_j-u\|^2}{2}
+\frac{a_j^2}{2}\|g_j\|^2 .
\end{equation*}
Since $\omega_j=j(j+1)/(4\lambda)$, we have $a_j^2\le\omega_j/\lambda$, so the negative squared
norm term in \eqref{eq:3.8} offsets the last term. Let
\begin{equation*}
\Phi_j=\omega_j\bigl(h(y_j)-h(u)\bigr)+\frac12\|z_j-u\|^2,
\end{equation*}
so that $\mathbb E[\Phi_j-\Phi_{j-1}]\le9\omega_j V/(\lambda m)$.

Summing over all rounds and using $\Phi_0\le S^2/2$,
$\sum_{j=1}^T\omega_j/\omega_T=(T+2)/3\le T$, and $F\le h\le F+\eta/8$ gives
\begin{equation*}
\begin{aligned}
\mathbb E q_x(\pi(y_T))-m_x
&\le \mathbb E F(y_T)-F(u)\\
&\le \frac{\eta}{8}+\frac{2\lambda S^2}{T^2}
+\frac{9TH^2e^{s/4}}{\lambda m}\\
&\le \left(\frac18+\frac14+\frac{72}{160}\right)\eta
<\eta .
\end{aligned}
\end{equation*}
The last step uses $\lambda=T^2\eta/(8S^2)$ and $mT\ge160D^2e^{s/4}$.
\end{proof}

\subsection{Two query budgets}\label{sec:3.4}

\begin{proof}[Proof of Theorem~\ref{thm:2}]
For each local problem, Proposition~\ref{prop:1} applies conditionally on the preceding history.
Thus \eqref{eq:3.3} holds, and the returned point $x_I$ meets the stationarity tolerance with
probability at least $p$. The query costs satisfy
\begin{equation*}
R\le J(1+T),~~ Q\le J(1+mT),~~
mT\le 160D^2e^{s/4}+T .
\end{equation*}
Substituting $J=\lceil32A/\delta\rceil$ and $D=40(\kappa+1/2)/\delta$ gives the following two
bounds for any $s>0$,
\begin{equation}\label{eq:3.9}
\begin{aligned}
R&\le C_p(1+A)\left[1+\kappa(d/s)^{1/4}
+\frac{\kappa^2e^{s/4}}{P}\right],\\
Q&\le C_p(1+A)\left[1+\kappa(d/s)^{1/4}
+\kappa^2e^{s/4}\right].
\end{aligned}
\end{equation}

\textbf{Limiting only the number of queries per round.} For $P\ge2$, take $s=\log P$. Then
$e^{s/4}/P=P^{-3/4}$, which gives \eqref{eq:3.2}. In the example with $A=\kappa^2$,
$P=\lceil\log\kappa\rceil$, and $d=\lceil\kappa^4\rceil$, only $O_p(\kappa^4(\log\kappa)^{1/4})$
queries suffice to achieve the stated round bound.

\textbf{Also controlling the total number of queries.} If $\kappa d^{1/4}+\kappa^2/P\le\kappa^2$,
take $s=1$. Then $d\le\kappa^4$, and \eqref{eq:3.9} gives both bounds in \eqref{eq:3.1}.

If $\kappa d^{1/4}+\kappa^2/P>\kappa^2$, use the serial projected subgradient method
at each center~\citep[Theorem~3.2]{bubeck2015}. This choice also covers $P=1$. Take
\begin{equation*}
n=\left\lceil(LS/\eta)^2\right\rceil,~~
\alpha=\frac{S}{L\sqrt n}.
\end{equation*}
Start at $u_1=0$. At each step, choose $b_i\in\partial q_x(u_i)$ and set
$u_{i+1}=\Pi_C(u_i-\alpha b_i)$. Return $\bar u=n^{-1}\sum_{i=1}^n u_i$. Each step requires just
one query at $x+u_i$. For any $u_*\in\arg\min_C q_x$, the nonexpansiveness of projection and the
subgradient inequality give
\begin{equation*}
2\alpha\bigl(q_x(u_i)-q_x(u_*)\bigr)
\le\|u_i-u_*\|^2-\|u_{i+1}-u_*\|^2+\alpha^2L^2.
\end{equation*}
Summing and using convexity gives $q_x(\bar u)-m_x\le S^2/(2\alpha n)+\alpha L^2/2\le\eta$. Thus
in this case $R=Q=Jn\le C_p(1+A)\kappa^2$. The choice of method depends only on the known
parameters. This proves \eqref{eq:3.1}.
\end{proof}

The bounds in \eqref{eq:3.9} show the cost of allowing larger shifts. Changing $s$ from $1$ to
$\log P$ multiplies the dimension-dependent term in the round bound by $(\log P)^{-1/4}$ and
changes $\kappa^2e^{s/4}$ in the bound on the total number of queries to $\kappa^2P^{1/4}$. If
the total number of queries must be of the same order as the serial benchmark, then as
$\kappa,P\to\infty$ with $A\ge1$, the condition $d=o(\kappa^4)$ suffices for \eqref{eq:3.1} to
guarantee $R=o(A\kappa^2)$.

\section{Construction of hard instances and their approximate stationary points}\label{sec:4}

In the algorithm of the previous section, the initial objective gap affects only the number of
local problems. To prove the upper bound on the dimension threshold, we need to construct hard
instances in $O(\kappa^4\log(2P))$ dimensions for which the required number of query rounds also
grows linearly with $A$.

When $A=\kappa^2$, the target lower bound is
$\Omega(\kappa^4)$ query rounds, yet for convex functions $O(\kappa^2(1+\log\kappa)^3)$
sequential queries suffice in any dimension. After proving this upper bound, we use a single
convex stage to show how the geometry limits what each query reveals. We then link several
such stages using nonconvex terms so that the round lower bound grows with $A$.
The single stage also lets us take a smaller absolute constant $A_0$ in Theorem~\ref{thm:1}.

\subsection{Dependence on the initial objective gap for convex functions}\label{sec:4.1}

\begin{proposition}[The convex subclass]\label{prop:2}
If $f\in\mathcal F_d(G,\rho,\Delta)$ is convex, there is a deterministic algorithm that uses
\begin{equation*}
O\!\left(\kappa^2[1+\log(1+A)]^3\right)
\end{equation*}
sequential queries to find a point satisfying $\|\nabla f_{1/(2\rho)}(x)\|\le\varepsilon$. This
bound is independent of the dimension and does not require $f$ to attain its infimum.
\end{proposition}

\begin{proof}
For a given center $c$ and parameter $\mu>0$, let $y$ be the minimizer of
$f(z)+(\mu/2)\|z-c\|^2$. The vector $\mu(c-y)$ belongs to $\partial f(y)$. At the initial center
$c=0$, choosing $\mu$ sufficiently small allows us to bound the norm of this vector in terms of
the initial objective gap. We adapt the gradual regularization scheme of
Allen-Zhu~\citep[Algorithms~3 and~4]{allenzhu2018} in the nonsmooth setting of
Davis and Drusvyatskiy~\citep[Algorithms~2 and~3]{davis2018complexity}.
We double the parameter at each step and move the center to keep the change in this vector small. When the
parameter reaches $2\rho$, the vector is precisely the desired Moreau envelope gradient.

Let $J=\lceil\log_2(1+16A)\rceil$, $\mu_i=2^{i-J}\cdot 2\rho$, and $c_0=0$. For $0\le i\le J$,
write
\begin{equation*}
H_i(z)=f(z)+\frac{\mu_i}{2}\|z-c_i\|^2,~~
y_i=\arg\min_z H_i(z),~~ g_i=\mu_i(c_i-y_i).
\end{equation*}
For $i=0,\ldots,J-1$, compute an approximate solution $h_i$ and update the center so that
\begin{equation}\label{eq:4.1}
\|h_i-y_i\|\le\frac{\varepsilon}{2J\mu_i},
~~ c_{i+1}=\frac{c_i+h_i}{2}.
\end{equation}
Completing the square shows that $H_{i+1}(z)$ and $H_i(z)+(\mu_i/2)\|z-h_i\|^2$ differ only by a
constant. The algorithm returns $c_J$ without computing $y_J$.

Since $H_0(y_0)\le f(0)$, we have $\|g_0\|\le\sqrt{2\mu_0\Delta}\le\varepsilon/2$. Let
$d_i=g_{i+1}-g_i$. Substituting \eqref{eq:4.1} into the definition of $g_{i+1}$ gives
\begin{equation*}
d_i=\mu_i(h_i-y_i)-2\mu_i(y_{i+1}-y_i).
\end{equation*}
Since $g_i\in\partial f(y_i)$, monotonicity of the convex
subdifferential~\citep[Theorem~12.17]{rockafellar1998} gives
$\langle d_i,y_{i+1}-y_i\rangle\ge0$. Taking the inner product of the preceding identity with
$d_i$ yields $\|d_i\|\le\mu_i\|h_i-y_i\|\le\varepsilon/(2J)$. Hence
\begin{equation*}
\|\nabla f_{1/(2\rho)}(c_J)\|=\|g_J\|
\le\|g_0\|+\sum_{i=0}^{J-1}\|d_i\|\le\varepsilon .
\end{equation*}
It remains to show how to implement \eqref{eq:4.1}. Since $\|g_i\|\le G$, the ball
$C_i=B(c_i,G/\mu_i)$ contains $y_i$, and every subgradient of $H_i$ on this ball has norm at most
$2G$. Start at $z_1=c_i$. At each step, query $f$ once, denote the minimum-norm element of
$\partial H_i(z_t)$ by $b_t$, and set
\begin{equation*}
z_{t+1}=\Pi_{C_i}\left(z_t-\frac{b_t}{\mu_i(t+1)}\right).
\end{equation*}
Write $r_t=\|z_t-y_i\|$. Strong convexity of $H_i$ gives
$\langle b_t,z_t-y_i\rangle\ge\mu_i r_t^2$. By nonexpansiveness of the projection, we obtain
\begin{equation*}
r_{t+1}^2\le\frac{t-1}{t+1}r_t^2+
\frac{4G^2}{\mu_i^2(t+1)^2}.
\end{equation*}
Starting from $r_1\le G/\mu_i$, induction gives $r_t^2\le4G^2/(\mu_i^2t)$. Thus it suffices to
take $T=\lceil(4\kappa J)^2\rceil$ each time and set $h_i=z_{T+1}$. The total number of queries
is $JT=O(\kappa^2J^3)$.
\end{proof}

Since $(1+\log(1+A))^3=o(A)$ as $A\to\infty$, sustaining a lower bound of $\Omega(A\kappa^2)$
query rounds requires the family of hard instances to include nonconvex functions.

\subsection{A single-stage convex construction}\label{sec:4.2}

Suppose there are $M$ stages, each using $N$ hidden directions. If we take $M\asymp A$ and
$N\asymp\kappa^2$, then $MN$ has the same order as the target number of query rounds. We first
construct the convex functions common to all stages. For $M=1$, we then derive necessary
conditions on the projections of an approximate stationary point onto the hidden directions.

Throughout the rest of this section, fix integers $N\ge16$, $1\le M\le N$, and $K\ge MN$. In
$\mathbb R^K$, choose $MN$ mutually orthogonal unit vectors $u_{mj}$. We refer to $u_{mj}$ as the
vector in group $m$, column $j$, where $1\le m\le M$ and $1\le j\le N$. The results of this
section hold for every such choice of directions.

For stage $m$, we keep the intercepts of Liu~\citep[Section~3.1]{liu2026} and rescale
the slopes to obtain the affine functions
\begin{equation}\label{eq:4.2}
l_{mj}(X)=1+\frac{N-j}{16N}
-\frac{\sqrt N}{8}\langle u_{mj},X\rangle .
\end{equation}
At the origin, the values of consecutive terms differ by $1/(16N)$. To have $l_{mj}(X)\le1/4$ for
every column, the projection onto each $u_{mj}$ must be at least $6/\sqrt N$. The difficulty is
that the algorithm can query points arbitrarily far from the origin. Even if the query direction
is nearly orthogonal to an unknown direction, increasing the norm of the query point may still
make the corresponding affine function the largest term.

By \eqref{eq:4.2}, to preserve the order of adjacent branches, it suffices to bound the absolute
projections onto both columns by a sufficiently small constant multiple of $N^{-3/2}$. To ensure
that such fine comparisons are needed only when the query point lies within distance
$O(N^{-1/2})$ of the span of the revealed directions, we include a faster-growing convex branch
in the maximum~\citep[Sections~2.3--2.4]{bubeck2019}. Let $z$ be the component of the query orthogonal to that
span. When $\|z\|=O(N^{-1/2})$, it suffices to bound the absolute projections by a small
multiple of $\|z\|/N$. The relative scale $1/N$ is the standard deviation of the projection
of a uniformly random unit vector in $N^2$ dimensions onto a fixed unit direction.

This convex branch must itself avoid revealing unknown directions.
Nie, Shyam, and Bullins~\citep[Section~5.2 and Lemma~30]{nie2026} constrain the projection
of each slope onto individual directions. Here we bound the sum of absolute projections
over each prefix. For now let $0<\alpha<1/2$ and set
\begin{equation}\label{eq:4.3}
E=\left\{e\in\mathbb R^K:\ \|e\|\le1,~
\sum_{i=1}^j|\langle u_{mi},e\rangle|
\le\alpha(1+j/N),~ 1\le m\le M,\ 1\le j\le N\right\}.
\end{equation}
In \eqref{eq:4.3}, each group has an initial allowance of $\alpha$ for the sum of absolute
projections, plus $\alpha/N$ per column. Individual projections may thus exceed $\alpha/N$.
To exclude later affine branches from the maximum, we compare them with one retained branch
in the same group. The intercept drops by $t/(16N)$ over $t$ columns, leaving more room for
large projections as $t$ grows.

Define
\begin{equation*}
W(X)=-16+\max_{e\in E}
\left\{\sqrt N\langle e,X\rangle-\tfrac12\|e\|^2\right\},
~~
D(X)=\frac{\sqrt N}{8}(\|X\|-32).
\end{equation*}
If $z\ne0$ and $z/\|z\|\in E$, taking $e=z/\|z\|$ gives $W(X)\ge\sqrt N\|z\|-16-\tfrac12$.
For every unrevealed column $u_{mj}$, orthogonality gives
$l_{mj}(X)\le\tfrac{17}{16}+\tfrac{\sqrt N}{8}\|z\|$. The quadratic term ensures that the unique maximizer is
$\Pi_E(\sqrt N X)$. Suppose we temporarily remove some prefix constraints and the maximizer of
the relaxed problem satisfies all the removed constraints strictly. By continuity of the
projection, there is a neighborhood of $X$ in which removing these constraints leaves $W$
unchanged. The radial function $D$ bounds the norm of points with low function values in every
direction.

When $M=1$, set
\begin{equation}\label{eq:4.4}
B_1(X)=\max\left\{0,W(X),D(X),\max_j(l_{1j}(X)-1/4)\right\}.
\end{equation}
This function is convex and $\sqrt N$-Lipschitz, with $B_1(0)<1$. For each group, we can make
all its affine functions negative by taking equal steps along its directions. For general $M$,
set
\begin{equation*}
X_m^*=\frac{16}{\sqrt N}\sum_{j=1}^N u_{mj}.
\end{equation*}
By orthogonality and the constraint in \eqref{eq:4.3} with $j=N$,
\begin{equation}\label{eq:4.5}
\|X_m^*\|=16,~~ W(X_m^*)\le-16+32\alpha<0,~~
l_{mj}(X_m^*)\le17/16-2 .
\end{equation}
In particular, $B_1(X_1^*)=0$.

We will use the same comparison in the single-stage and multistage constructions. Suppose a
convex function $J$ satisfies $J\ge\max\{0,D\}$ and $J(X_m^*)=0$. To ensure that a small
subgradient forces $J(X)<1/8$, fix an absolute $\delta_0>0$ with $(33+16)\delta_0<1/8$.
If $b\in\partial_{\mathrm{cvx}}J(X)$ and $\|b\|\le\delta_0$, then
\begin{equation*}
D(X)\le J(X)\le\langle b,X-X_m^*\rangle\le\delta_0(\|X\|+16).
\end{equation*}
For $\|X\|\ge33$, the left side is at least $(\|X\|-32)/2$, which exceeds the right side.
Thus $\|X\|<33$ and $J(X)<1/8$.

Since $B_1$ is convex, we may take its weak convexity parameter to be $1$ and use the
envelope $(B_1)_{1/2}$. Applying the comparison above at the proximal point forces large
projections onto every column. Most remain large at the output point.

\begin{lemma}[Projection requirements for a single stage]\label{lem:3}
If $\|\nabla(B_1)_{1/2}(X)\|\le\delta_0$, then $\|X\|<34$, and more than $7N/8$ indices
satisfy
\begin{equation*}
\sqrt N\langle u_{1j},X\rangle>4+1/8 .
\end{equation*}
\end{lemma}

\begin{proof}
Let $X'$ be the corresponding proximal point. Then $2(X-X')\in\partial B_1(X')$ and
$2\|X-X'\|\le\delta_0$. The comparison above gives $\|X'\|<33$ and $B_1(X')<1/8$.
Hence $\|X\|<34$, and by \eqref{eq:4.4} every $j$ satisfies
$\sqrt N\langle u_{1j},X'\rangle>8(3/4-1/8)=5$.

Let $I$ be the set of indices for which the projection requirement in the lemma fails at $X$. For
each $j\in I$, the absolute projection of the displacement from $X'$ to $X$ onto the
corresponding direction exceeds $(7/8)/\sqrt N$. By orthogonality,
\begin{equation*}
\frac{|I|}{N}\left(\frac78\right)^2
\le\|X-X'\|^2\le\frac{\delta_0^2}{4}.
\end{equation*}
Thus $|I|<N/8$.
\end{proof}

\subsection{How the stages share the same coordinates}\label{sec:4.3}

If we include all $MN$ affine branches in \eqref{eq:4.4} at once, then making all of them
nonpositive requires
\begin{equation*}
\|X\|^2\ge\sum_{m,j}\langle u_{mj},X\rangle^2\ge36M.
\end{equation*}
Yet $D(X)\le0$ requires $\|X\|\le32$. For sufficiently large $M$, these two conditions are
incompatible. To allow $X$ to shift from one group of directions to another, we need to record
the completed stages elsewhere.

Following Li and Pan~\citep[Section~4.2]{li2026} and Liu~\citep[Section~3.1]{liu2026},
we pass progress between adjacent stages. We introduce $p_m\in[0,1]$ and adopt the conventions $p_0=1$ and $p_{M+1}=0$. We replace the affine
branches of group $m$ by
\begin{equation}\label{eq:4.6}
l_{mj}(X)+p_{m-1}-2p_m-5/4 .
\end{equation}
Consider two stages as an example. When $(p_1,p_2)=(0,0)$, the branches of the first group are
$l_{1j}(X)-1/4$, and those of the second group are all negative at the origin. When
$(p_1,p_2)=(1,0)$, the branches of the second group become $l_{2j}(X)-1/4$. Now take $X=X_2^*$.
By orthogonality, the branches of the first group are bounded above by $17/16+1-2-5/4<0$. Thus
the first group of constraints remains satisfied even if all projections of $X$ onto the
directions of the first group return to zero.

The progress variables must meet two requirements. An approximate stationary point must exhibit
sufficient progress at every stage. The direction that increases progress at a given stage should
become apparent only after the algorithm has learned enough about the corresponding group.

\textbf{Progress variables.} Take an integer $k\ge1$, let
$Z=(X,Y_1,\ldots,Y_M)\in\mathbb R^{K+Mk}$, and in each copy of $\mathbb R^k$ fix a unit vector
$v_m$. Write $r=\|X\|$, $r_m=\|Y_m\|$, and $t_m=\langle v_m,Y_m\rangle$. We use the same
continuously differentiable nondecreasing function
\begin{equation*}
q(s)=
\begin{cases}
0,&s\le0,\\
3s^2-2s^3,&0<s<1,\\
1,&s\ge1
\end{cases}
\end{equation*}
to define two radial cutoff functions $\chi_X(r)=q((128-r)/64)$ and $\chi_Y(r_m)=q((8-r_m)/4)$.
Set
\begin{equation*}
p_m=\chi_Y(r_m)q(t_m-1).
\end{equation*}
When $r_m\le4$, $t_m\le1$ implies $p_m=0$ and $t_m\ge2$ implies $p_m=1$. When $r_m\ge8$, $p_m$ is
identically zero. Thus $p_m>0$ requires both $\|Y_m\|<8$ and $\langle v_m,Y_m\rangle>1$. If
$\langle v_m,Y_m\rangle\le\|Y_m\|/8$, then multiplying $Y_m$ by any factor greater than one still
gives $p_m=0$.

\textbf{From projections to progress.} Consider the maximum of $0,W,D$ and the branches
in \eqref{eq:4.6}. Only the branches of the next group can increase with $p_m$, and their
slope in $p_m$ is $1$. Subtracting $2\sum_m p_m$ therefore favors progress. Yet the resulting
function has a stationary point with zero progress at every stage. Take $X=X_1^*$ and $Y_1=\cdots=Y_M=0$. All
the stage progress variables $p_m$ vanish throughout a neighborhood of this point. By
\eqref{eq:4.5} and orthogonality, all the branches in \eqref{eq:4.6} as well as $W,D$ are
strictly negative. The resulting function is therefore identically zero near this point.

Thus, once $X$ has sufficiently many positive projections in group $m$, the direction $v_m$
should become a descent direction. To this end, define
\begin{equation}\label{eq:4.7}
s_m(X)=\frac1N\sum_{j=1}^N
q\left(\frac{\sqrt N\langle u_{mj},X\rangle-1/8}{4}\right),
~~
a_m(X)=\chi_X(r)(s_m(X)-1/8)_+^2 .
\end{equation}
If group $m$ has at most $N/8$ columns satisfying $\sqrt N\langle u_{mj},X\rangle>1/8$, then
$a_m=0$. Under the assumptions of Lemma~\ref{lem:3}, more than $7N/8$ summands in the first group
equal $1$, so $s_1>7/8$. Since $\|X\|<34$, we also have $\chi_X=1$, and hence $a_1>(3/4)^2$.

We can now fix $\alpha$ in \eqref{eq:4.3}. Choose an absolute $\alpha>0$ with
$128\alpha<1/8$. On the support of $\chi_X$, any column satisfying
$\sqrt N|\langle u_{mj},X\rangle|\le\alpha\|X\|$ then contributes zero to $s_m$.

As $X$ shifts to the next group, $a_m(X)$ can fall back to zero even if stage $m$ is incomplete.
We therefore add $p_{m+1}$ to $a_m$ so that progress at the next stage still favors motion
along $v_m$. Set
\begin{equation*}
\phi(t)=\int_{-5}^{t}q(s+5)q(3-s)\,ds,~~
\mathcal R(w)=20\int_0^w q(s-3)\,ds~(w\ge0).
\end{equation*}
Here $0\le\phi\le8$, $0\le\phi'\le1$, and on $[-4,2]$ we have $\phi'=1$. The radial penalty
$\mathcal R$ vanishes on $[0,3]$ and has slope $20$ on $[4,\infty)$. Starting the penalty at
radius $3$ keeps its gradient from canceling a nonzero term along $-v_m$ while $t_m\le2$.
Indeed, for $r_m>3$ and $t_m\le2$ we have $\langle Y_m/r_m,v_m\rangle=t_m/r_m\le2/3$.

Write $Y=(Y_1,\ldots,Y_M)$. With coupling strength $\eta>0$, define
\begin{equation}\label{eq:4.8}
\begin{aligned}
B(Z)&=\max\left\{0,W(X),D(X),
\max_{m,j}\bigl(l_{mj}(X)+p_{m-1}-2p_m-5/4\bigr)\right\},\\
\Psi(Z)&=\sum_{m=1}^M\bigl(a_m(X)+p_{m+1}\bigr)\phi(t_m),\\
F(Z)&=B(Z)-2\sum_{m=1}^M p_m-\eta\Psi(Z)+\sum_{m=1}^M \mathcal R(r_m).
\end{aligned}
\end{equation}
For fixed $Y$, the branches in \eqref{eq:4.6} are affine in $X$, so $B(\cdot,Y)$ is convex.
When $r_m\le3$ and $t_m<1$, moving in direction $v_m$
in the $Y_m$ block gives a directional derivative of $F$ equal to $-\eta(a_m+p_{m+1})$. Returning
to the example with $X=X_1^*$ and $Y=0$, we have $s_1=1$, and the directional derivative along
$v_1$ is $-\eta(7/8)^2<0$.

The coefficient $a_m+p_{m+1}$ also controls whether the term involving $\phi(t_m)$ can
reveal $v_m$. If we simplify $\Psi$ to $\sum_m\phi(t_m)$, then, since $\phi'(0)=1$, a single query at the origin
reveals all the progress directions through the $Y_m$ components $-\eta v_m$. The algorithm can
then output $(0,3v_1,\ldots,3v_M)$. At this point, for every $m$, we have $p_m=1$ and
$\nabla p_m=0$. Both $a_m$ and $B$ vanish in a neighborhood of this point, and
$\phi'(3)=\mathcal R'(3)=0$. Thus this point is stationary for both the simplified function and
the original one.

In \eqref{eq:4.8}, if at most $N/8$ columns of the current group satisfy
$\sqrt N\langle u_{mj},X\rangle>1/8$ and progress in the next group is zero, then
$a_m+p_{m+1}=0$. As long as these conditions persist near the query point, the entire product
vanishes in that neighborhood, so even the complete subdifferential reveals no information about
$v_m$ through this term.

With $X$ shared across stages, the total dimension is $K+Mk$. If $K=O(N^2\log(2P))$ and
$k=O(N\log(2P))$, then $M\le N$ implies that the total dimension is $O(N^2\log(2P))$.
To choose the coupling strength, we need to bound the effect of all the stages together on the
shared variable $X$.

\begin{lemma}[Function parameters]\label{lem:4}
There are absolute constants $C_X,C_F,\lambda\ge1$ such that $\|\nabla_X\Psi\|\le C_X$ and
$\|\nabla p_m\|\le2$ for every $m$. For $0<\eta\le\delta_0$, adding the terms outside $B$ in
\eqref{eq:4.8} to each branch of $B$ gives $\lambda$-weakly convex functions. Their maximum
$F$ satisfies
\begin{equation}\label{eq:4.9}
\operatorname{Lip}(F)\le C_F\sqrt N,~~
F+\frac{\lambda}{2}\|\cdot\|^2\ \text{is convex},~~
2M\le F(0)-\inf F\le4M .
\end{equation}
\end{lemma}

To see why $\|\nabla_X\Psi\|$ stays bounded as $M$ grows, observe that by
$q(s)\le3(s_+)^2$ and the orthogonality of all the directions,
\begin{equation}\label{eq:4.10}
\sum_m(s_m-1/8)_+^2\le\sum_m s_m
\le\frac{3}{16}\sum_{m,j}\langle u_{mj},X\rangle^2
\le\frac{3}{16}\|X\|^2.
\end{equation}
On the support of $\chi_X$, the right-hand side is bounded by an absolute constant. The
gradients of the $s_m$ lie in mutually orthogonal subspaces. Their contributions to the squared
gradient norm therefore add, and \eqref{eq:4.10} controls the sum after weighting by
$(s_m-1/8)_+$.

In each branch of $F$, only a constant number of terms depend on a given block $Y_m$,
and each has bounded gradient. The $Y$ coordinates therefore contribute $O(\sqrt M)$ to
the Lipschitz bound, which is $O(\sqrt N)$ since $M\le N$. Appendix~\ref{app:B} gives
the derivative estimates and proves measurability of the complete subdifferential.

The initial objective gap grows linearly with $M$. At the origin, all $p_m$ with $m\ge1$ and all
$a_m$ vanish. Since $p_0=1$, the affine branches of the first group have values
$3/4+(N-j)/(16N)$, and those of all other groups are negative. Thus $F(0)=3/4+(N-1)/(16N)<1$.
Take $X=0$ and $Y_m=2v_m$. Then $p_m=1$ for all stages, and both $B$ and the radial penalties
vanish, so $F(Z)\le-2M$. Since each summand in $\Psi$ is at most $16$, we have
$F\ge-2M-16\eta M$. The choice $\eta\le\delta_0$ gives \eqref{eq:4.9}.

\subsection{Necessary projection conditions for approximate stationary points}\label{sec:4.4}

The coupling must preserve the comparison preceding Lemma~\ref{lem:3} while creating
descent along a progress direction. We first bound its effect on the $X$ component by
$\delta_0/2$, then choose the stationarity tolerance small enough to detect descent of order
$\eta$. Accordingly, fix $\eta$ and then $\delta$ as absolute constants satisfying
\begin{equation*}
0<\eta\le\frac{\delta_0}{2C_X},~~ 0<\delta\le\frac{\eta}{4}.
\end{equation*}
Call a stage complete at $Z$ if $p_m(Z)>1/2$. Progress can increase or decrease across queries.
At a point with a small subgradient, however, the $Y_m$ components force the completed stages
to form a prefix. The $X$ component then rules out a first incomplete stage.

\begin{proposition}[Small subgradients and stage progress]\label{prop:3}
If some $g\in\partial F(Z)$ satisfies $\|g\|\le\delta$, then $p_m(Z)\ge1-\delta$ for every $m$.
If $\|\nabla F_{1/(2\lambda)}(Z)\|\le\delta$, then for every $1\le m\le M$,
\begin{equation}\label{eq:4.11}
p_m(Z)\ge 1-\delta-\frac{\delta}{\lambda}>0,
~~
\|Y_m\|<8,~~ \langle v_m,Y_m\rangle>1 .
\end{equation}
\end{proposition}

\begin{proof}
Suppose $g\in\partial F(Z)$ and $\|g\|\le\delta$. By Lemma~\ref{lem:4}, adding the same quadratic
term $\lambda\|Z\|^2/2$ to each branch makes every branch convex. Applying the max rule for convex
subdifferentials~\citep[Theorem~3.50]{beck2017} and then subtracting $\lambda Z$, we can
express $g$ as a convex combination of subgradients of the branches that attain the maximum at
$Z$.

Let $\omega_m$ be the total weight on branches $(m,j)$, $1\le j\le N$, and set $\omega_{M+1}=0$.
Write $e_m=Y_m/r_m$, with the convention that when $r_m=0$ we set $e_m=0$. By \eqref{eq:4.6} and
\eqref{eq:4.8},
\begin{equation}\label{eq:4.12}
\begin{aligned}
g_X&=b-\eta\nabla_X\Psi,~~ b\in\partial_{\mathrm{cvx}} B(\cdot,Y)(X),\\
g_{Y_m}&=\mathcal R'(r_m)e_m-c_m\nabla p_m
-\eta(a_m+p_{m+1})\phi'(t_m)v_m,\\
c_m&=2+2\omega_m-\omega_{m+1}
+\eta\phi_{m-1}.
\end{aligned}
\end{equation}
Here $\phi_0=0$ and $\phi_i=\phi(t_i)$ for $i\ge1$. Since $0\le\omega_i\le1$ and
$0\le\phi_i\le8$, even if branches from several groups attain the maximum simultaneously, we
still have $1\le c_m\le4+8\eta<5$.

\textbf{The completed stages form a prefix.} If $r_m\ge4$ for some stage, then Lemma~\ref{lem:4}
gives $\|g_{Y_m}\|\ge20-5\cdot2-2\eta>\delta$. Hence $r_m<4$ for every stage, so $p_m=q(t_m-1)$.
If $t_m\le2$, then $|t_m|\le r_m<4$ gives $-4<t_m\le2$. In this case $\phi'(t_m)=1$, so
\begin{equation*}
g_{Y_m}=\mathcal R'(r_m)e_m-d_m v_m,~~
d_m=c_m q'(t_m-1)+\eta(a_m+p_{m+1})\ge0.
\end{equation*}
When $r_m\le3$, the first term vanishes. When $3<r_m<4$, we have
$\langle e_m,v_m\rangle=t_m/r_m\le2/3$, so for any $w\ge0$,
\begin{equation*}
\|we_m-d_m v_m\|^2\ge(w-2d_m/3)^2+5d_m^2/9.
\end{equation*}
Both cases give $d_m\le2\delta$. Since $c_m\ge1$ and all terms are nonnegative,
\begin{equation}\label{eq:4.13}
t_m\le2~\Longrightarrow~
q'(t_m-1)\le2\delta,~~
a_m+p_{m+1}\le 2\delta/\eta\le1/2.
\end{equation}
The transition function satisfies $q'(s)\ge2\min\{q(s),1-q(s)\}$. Indeed, for
$0\le s\le1/2$ we have $q(s)\le3s^2\le q'(s)/2$, and the other half follows by symmetry.
Thus \eqref{eq:4.13} puts each $p_m$ within $\delta$ of $0$ or $1$ (if $t_m>2$, then $p_m=1$).
An incomplete stage has $t_m<2$, so $p_{m+1}\le1/2$ by the same estimate. Hence the
completed stages form a possibly empty prefix.

\textbf{A comparison point from the first incomplete stage.} Suppose some stage remains
incomplete, and let $m$ be the first such index. Keep $Y$ fixed and replace $X$ by the comparison
point $X_m^*$ in \eqref{eq:4.5}. At this point $W$, $D$, and all branches of group $m$ are
strictly negative. For $i\ne m$, orthogonality gives $l_{ij}(X_m^*)\le17/16$. Earlier stages have
$p_i\ge1-\delta$, and later stages have $p_{i-1}\le\delta$. In either case
$p_{i-1}-2p_i\le\delta$, so their branches are bounded above by $17/16+\delta-5/4<0$.
Thus $B(X_m^*,Y)=0$.

We can now apply the single-stage comparison to $J=B(\cdot,Y)$. Indeed, $J\ge\max\{0,D\}$ and
\eqref{eq:4.12} gives
\begin{equation}\label{eq:4.14}
\|b\|\le\|g_X\|+\eta\|\nabla_X\Psi\|\le\delta+\eta C_X\le\delta_0.
\end{equation}
It follows that $\|X\|<33$ and $B(Z)<1/8$. Since $p_{m-1}\ge1-\delta$ and $p_m\le\delta$,
the affine branches in \eqref{eq:4.6} force every column of group $m$ to satisfy
\begin{equation*}
\sqrt N\langle u_{mj},X\rangle>8(3/4-3\delta-1/8)>4+1/8 .
\end{equation*}
Thus $s_m=1$ and $\chi_X=1$, giving $a_m=(7/8)^2>1/2$. This contradicts
\eqref{eq:4.13} at the incomplete stage $m$. All stages are therefore complete, with
$p_m\ge1-\delta$.

\textbf{From the proximal point back to the output point.} Suppose
$\|\nabla F_{1/(2\lambda)}(Z)\|\le\delta$, and let $Z'$ be the corresponding proximal point. By
the proximal optimality condition,
\begin{equation*}
\nabla F_{1/(2\lambda)}(Z)=2\lambda(Z-Z')\in\partial F(Z').
\end{equation*}
Hence $p_m(Z')\ge1-\delta$. Since $p_m$ has Lipschitz constant at most $2$,
\begin{equation*}
p_m(Z)\ge p_m(Z')-2\|Z-Z'\|\ge 1-\delta-\frac{\delta}{\lambda}.
\end{equation*}
The definition of $p_m$ now gives \eqref{eq:4.11}.
\end{proof}

By \eqref{eq:4.11}, if the last block of the output satisfies
$\langle v_M,Y_M\rangle\le\|Y_M\|/8$, then the norm of the Moreau envelope gradient at the output
exceeds $\delta$.

\section{A lower bound on the number of randomized parallel query rounds}\label{sec:5}

To make it difficult for the algorithm to align its output with $v_M$, we choose the directions
at each stage at random, following the random rotation approach to oracle lower
bounds~\citep{woodworth2016,carmon2020}. We simulate the algorithm in an auxiliary run that does not depend on
$v_M$. We will show that, within the prescribed number of rounds, the two runs give the same
responses and output with high probability. A spherical projection estimate for the auxiliary
output, together with \eqref{eq:4.11}, then bounds the probability that the actual output meets
the stationarity criterion.

\begin{theorem}[Randomized parallel query lower bound]\label{thm:3}
There exist absolute constants $A_0,c_*,C_*>0$. For any $A_0\le A\le\kappa^2$, any integer
$P\ge1$, and any $0<\zeta<1$, there is an integer dimension
\begin{equation}\label{eq:5.1}
d\le C_*\kappa^4\log(2P/\zeta),
\end{equation}
with the following property. Consider any randomized algorithm that makes at most $P$ queries per
round and runs for at most $\lfloor c_*A\kappa^2\rfloor$ rounds. There is a fixed
$f\in\mathcal F_d(G,\rho,\Delta)$ for which the output $\widehat x$ satisfies
\begin{equation*}
\mathbb P\!\left\{\|\nabla f_{1/(2\rho)}(\widehat x)\|>\varepsilon\right\}
\ge1-\zeta .
\end{equation*}
The probability is over the private randomness of the algorithm alone. The hard instance may
depend on the algorithm but is fixed before the algorithm draws its random seed.
\end{theorem}

We first prove the lower bound on the number of rounds at the scale of Section~\ref{sec:4}. We
then rescale the function to match the given $G,\rho,\Delta,\varepsilon$. We focus on the
multistage function $F$. The single-stage convex function $B_1$ requires a separate application
of Lemma~\ref{lem:3} only when we check the output.

\subsection{Directions needed in one query round}\label{sec:5.1}

As in the construction of Section~\ref{sec:4}, suppose that $N\ge16$ and $1\le M\le N$. In
$\mathbb R^K$, draw a frame of $MN$ orthonormal vectors $u_{nj}$ from the rotation-invariant
distribution. The directions $v_n$ are independent and uniformly distributed on the unit sphere
in $\mathbb R^k$. They are also independent of the frame. The private seed of the algorithm is
independent of all the directions.

\textbf{Ordering the directions by layer.} If group $n$ has at most $N/8$ columns satisfying
$\sqrt N\langle u_{nj},X\rangle>1/8$, then $a_n(X)=0$. This suggests placing the first
$L=\lfloor N/8\rfloor$ columns of the group before the progress direction $v_n$ and the first
column of the next group. As in Li and Pan~\citep[Section~5.2]{li2026} and
Liu~\citep[Section~3.1]{liu2026}, we let adjacent groups overlap by setting
\begin{equation}\label{eq:5.2}
\ell(u_{nj})=(n-1)L+j-1,~~
\ell(v_n)=nL .
\end{equation}
Equation \eqref{eq:5.2} allows different groups to share layers. For example, when $M\ge2$, layer
$L$ contains $v_1$, $u_{1,L+1}$, and $u_{2,1}$. Since the starting layers of adjacent groups are
$L$ layers apart, each layer contains at most $\lceil N/L\rceil\le16$ directions of type $u$.

Let $F_{<h}$ denote the function obtained by retaining only directions with layer indices
strictly less than $h$. For each omitted column $u_{nj}$, remove the corresponding affine branch,
the prefix constraint ending at that column, and the corresponding summand in $s_n$. Keep the
denominator equal to $N$. If $\ell(v_n)\ge h$, set both $p_n$ and $\phi(t_n)$ to zero. Retain
$p_0=1$ and all radial penalties. Denote the resulting slope set and regularized support function
by $E_{<h}$ and $W_{<h}$, respectively.

\textbf{Layers available in each segment.} Requiring at most one new layer per round leads to
a factor $\log(PN)$ in the dimension estimate under a direct union bound over all rounds,
queries, and directions. We therefore control the total number of layers used over a segment
of rounds.

Divide the query rounds into $M$ segments of $R_0=\lfloor L/2\rfloor$ rounds each.
Segment $m$ begins at $h_-=(m-1)L$. We plan to reproduce
the responses using only directions with layer indices less than $h_+=mL$. We allocate one layer
to each round and reserve the remaining layers, about half of the total, for the occasional
queries that require more than one layer. As long as each segment stays within its allotted
layers, even the last segment has no need for $v_M$.

Suppose that we have reproduced the preceding responses in this segment using directions with
layer indices less than $h$, where $h_-\le h\le h_+$. For each query point $Z=(X,Y_1,\ldots,Y_M)$
in the current round, let $z=z_h(X)$ be the projection of $X$ onto the orthogonal complement of
the span of the retained $u$ directions. For any unused column,
$\langle u_{nj},X\rangle=\langle u_{nj},z\rangle$. With $\alpha$ fixed in
Section~\ref{sec:4.3}, first suppose that every query in the batch satisfies
\begin{equation}\label{eq:5.3}
\begin{aligned}
\sum_{j:\,\ell(u_{nj})\ge h}|\langle u_{nj},z\rangle|
    &\le \alpha\|z\|/4 &&(1\le n\le M),\\
|\langle u_{nj},z\rangle|
    &\le \alpha\|z\|/\sqrt N &&(\ell(u_{nj})\ge h),\\
|\langle v_n,Y_n\rangle|
    &\le \|Y_n\|/32 &&(\ell(v_n)\ge h).
\end{aligned}
\end{equation}
The first line limits the total effect of the unused columns in each group on the slope
constraints. Together with the radial cutoffs, the last two lines ensure that the unused
directions have no effect on the progress variables or the smooth terms near the query points.
For groups with $n>m$, \eqref{eq:5.3} also ensures that the progress variable $p_{n-1}$ of the
preceding stage vanishes locally. In the first $m$ groups, a retained prefix may already meet
its bound with equality. We must control how much each extension adds to the prefix sum and
compare affine branches whose consecutive intercepts differ by only $1/(16N)$.

\textbf{Extra layers used in one round.} In \eqref{eq:4.3}, the bound on the prefix sum
increases by $\alpha/N$ per column. We set $\theta=\alpha/(8N)$ to leave room for the
change in the residual norm as we retain more columns. For $t=0,1,\ldots$, define the
largest normalized projection in layer $h+t$ over the first $m$ groups and the current batch by
\begin{equation*}
w_t=\max_{\substack{Z\ \text{in the batch},\ n\le m,\ j\\
                    \ell(u_{nj})=h+t}}
       \frac{|\langle u_{nj},z_h(X)\rangle|}{\|z_h(X)\|}.
\end{equation*}
We take the ratio to be zero when the residual vanishes and the maximum over an empty set to be
zero. To verify the omitted slope constraints in \eqref{eq:4.3}, we seek a layer such that
every prefix of the sequence starting there has average at most $\theta$.

To determine the last layer we need to retain to reproduce the responses to this batch, set
$S_0=0$ and $S_s=\sum_{t=0}^{s-1}(w_t-\theta)$. Denote the smallest nonnegative integer at which
$S_s$ attains its maximum by $\nu$. Since $w_t$ is eventually zero, $\nu$ exists. Comparing
$S_\nu$ with $S_0$ and $S_{\nu+j}$ gives
\begin{equation}\label{eq:5.4}
\sum_{t=0}^{\nu-1}w_t\ge\nu\theta,~~
\sum_{t=\nu}^{\nu+j-1}w_t\le j\theta~(j\ge1).
\end{equation}
We plan to add $1+\nu$ layers in this round. We retain layer $h+\nu$ itself as a reference
for comparing later affine branches in the same group. The second inequality in \eqref{eq:5.4} lets us
reproduce the responses. The first gives the cumulative projection required to add $\nu$ extra
layers. Since $\nu$ can depend on later layers, we fix a candidate sequence of layer counts
in advance and bound the probability that the first inequality holds at every step.

For example, suppose that $w_0,w_1,\ldots$ are $\theta/2,3\theta/2,0,\ldots$, respectively. The
second projection exceeds $\theta$, but the average of the first two is exactly $\theta$, so
$\nu=0$. If we change the second projection to $3\theta$, the maximum occurs at $s=2$, and we add
two extra layers in this round.

\subsection{When the truncated function gives complete query responses}\label{sec:5.2}

If we use $F_{<h_+}$ throughout each segment to answer queries, the history at the start of the
next segment depends only on the directions allowed so far and the algorithm's seed. We need
finer control within a segment. To apply conditional projection bounds to the next batch of
queries, we need to reproduce the responses in the current round using directions up to and
including layer $b=h+\nu$.

Removing a branch that ties for the maximum can leave the function value unchanged while altering
the subdifferential. We therefore compare both truncated functions with the original function in
a neighborhood of each query point.

\begin{lemma}[Local equality in one query round]\label{lem:5}
Suppose that the queries in the current round satisfy \eqref{eq:5.3} and that the nonnegative
integer $\nu$ satisfies the second inequality in \eqref{eq:5.4}. If $b=h+\nu<h_+$, then in some
neighborhood of each query point,
\begin{equation}\label{eq:5.5}
F_{<b+1}=F_{<h_+}=F .
\end{equation}
Hence the three functions give the same function value and the same complete subdifferential at
that point.
\end{lemma}

\begin{proof}
Fix a query point in the batch and write $z'=z_b(X)$. The number of columns with layer indices in
$[h,b)$ is at most $16\nu\le16L\le2N$. By orthogonality and the second line of \eqref{eq:5.3},
\begin{equation*}
\|z'\|^2\ge(1-2\alpha^2)\|z\|^2\ge\|z\|^2/4 .
\end{equation*}
Each column with layer index at least $b$ has the same inner product with $X$, $z$, and $z'$. We
first handle the slope constraints using the columns with layer indices less than $b$. We then
explain why we also need to retain layer $b$ among the affine branches.

\textbf{Slope constraints.} Consider the optimizer of $W_{<b}(X)$, denoted by $e_*$. Following
the residual comparison in Sections~9.2 and~13.1 of \citet{peng2026}, fix the coordinates of $e_*$ along
the columns with layer indices less than $b$. The feasible set for the remaining component is then a
ball centered at zero. By \eqref{eq:4.3} and the quadratic term in $W$, the component of $e_*$ in
the remaining orthogonal complement points along $z'$ and has norm at most one. If $z'=0$, this
component is zero.

For $n\le m$, the first column of the group has layer index at most $h_-$. If any columns of the
group have been omitted, they occupy consecutive layers starting at layer $b$. If $z'\ne0$, then
by \eqref{eq:5.4} the contribution of the $j$ newly added columns of any prefix to the sum of
absolute projections is at most
\begin{equation*}
\frac{\|z\|}{\|z'\|}
\sum_{t=\nu}^{\nu+j-1}w_t
\le2j\theta<\frac{\alpha j}{N}.
\end{equation*}
When $z'=0$, this contribution is zero. If the group already has retained columns, adding $j$
columns increases the upper bound in \eqref{eq:4.3} by $\alpha j/N$. If $n=m$ and $b=h_-$, the
group has no retained columns yet. In this case the contribution of the new columns is still
strictly less than $\alpha j/N<\alpha(1+j/N)$. Thus in both cases all the new constraints hold
strictly.

For $n>m$, the entire group has been omitted. By the first line of \eqref{eq:5.3} and
$\|z\|\le2\|z'\|$, the whole group contributes at most $\alpha/2<\alpha$. Since
$e_*=\Pi_{E_{<b}}(\sqrt N X)$ depends continuously on $X$, these finitely many strict
inequalities persist in a neighborhood of the query point. The feasible sets are nested, so
$W_{<b}$ agrees in this neighborhood with all the regularized support functions obtained by
imposing additional prefix constraints.

\textbf{Progress variables and smooth terms.} If $\ell(v_n)\ge b$ and $\|Y_n\|\le8$,
then \eqref{eq:5.3} gives $t_n\le8/32<1$. For $\|Y_n\|>8$, the cutoff $\chi_Y$ vanishes
locally. Thus $p_n$ vanishes near the query point in either case. If $\|X\|\le128$, every
column with layer index at least $b$ satisfies
$\sqrt N|\langle u_{nj},X\rangle|\le128\alpha<1/8$, so its term in $s_n$ vanishes locally.
For $\|X\|>128$, the cutoff $\chi_X$ vanishes locally.

When $\ell(v_n)\ge b$, at most $L$ columns in the group have layer indices less than $b$. Thus in
this neighborhood either $s_n\le L/N\le1/8$ or $\chi_X=0$, so $a_n=0$. Since $v_{n+1}$ has a
larger layer index (and for the last group we have $p_{M+1}=0$), $p_{n+1}$ also vanishes locally.
Hence even if $\phi(t_n)$ is nonzero, removing it has no effect on $(a_n+p_{n+1})\phi(t_n)$.

\textbf{Affine branches.} If $\|z'\|\ge32/\sqrt N$, take $e=z'/\|z'\|$. Its projections onto the
columns retained in $W_{<b}$ are all zero, and the preceding prefix estimates give $e\in E$. Thus
for any $\ell(u_{nj})\ge b$,
\begin{equation*}
W(X)\ge\sqrt N\|z'\|-16-\tfrac12
>\tfrac{17}{16}+\tfrac{\sqrt N}{8}\|z'\|\ge l_{nj}(X).
\end{equation*}
Here we used $\langle u_{nj},X\rangle=\langle u_{nj},z'\rangle$. Since
$p_{n-1}-2p_n-5/4\le-1/4$, none of the omitted branches can attain the maximum.

If $\|z'\|<32/\sqrt N$, consider columns with $n\le m$ and $\ell(u_{nj})=b+t$. From
$w_{\nu+t}\le(t+1)\theta$ and $\|z\|\le2\|z'\|$ we obtain
\begin{equation*}
\sqrt N|\langle u_{nj},X\rangle|\le64(t+1)\theta .
\end{equation*}
When $t\ge1$, the inequalities $(n-1)L\le h_-\le b<b+t\le(n-1)L+N-1$ imply that the group must
have a column in layer $b$. The affine branches corresponding to these two columns have identical
progress terms and intercepts that differ by $t/(16N)$. By \eqref{eq:4.2}, the branch in layer
$b$ exceeds the other by at least
\begin{equation*}
\frac{t}{16N}-8(t+2)\theta
\ge\frac{t}{N}\left(\frac1{16}-3\alpha\right)>0.
\end{equation*}
Since $F_{<b+1}$ retains layer $b$, removing the subsequent branches does not affect the maximum
in this group.

For $n>m$, we have $\ell(v_{n-1})\ge h_+>b$, so $p_{n-1}=0$. The first line of \eqref{eq:5.3}
gives $\sqrt N|\langle u_{nj},X\rangle|\le16\alpha$, so the entire branch is bounded above by
$17/16+2\alpha-5/4<0$.

All the strict inequalities persist in a sufficiently small neighborhood. By Lemma~\ref{lem:4}
and its proof, adding $\lambda\|Z\|^2/2$ to each of the three functions makes them convex. The
one-sided directional derivatives determine the convex subdifferential~\citep[Theorem~3.26]{beck2017},
so the
three functions have the same complete subdifferential.
\end{proof}

For the single-stage convex function $B_1$, set $M=1$ and retain only the variable $X$. Drop the
third line of \eqref{eq:5.3} and omit the discussion of the progress variables and smooth terms.
The arguments for the slope constraints and affine branches remain unchanged. This gives the
analogue of \eqref{eq:5.5} for $B_1$.

\subsection{Number of layers needed in one segment of queries}\label{sec:5.3}

Let $\mathcal H_h$ be generated by the private seed of the algorithm and all directions with
layer indices strictly less than $h$. Conditional on the resulting $\sigma$-algebra
$\mathcal H_h$, the unused columns form a uniformly distributed orthonormal frame in the
orthogonal complement of the span of the retained columns~\citep[Section~1.2]{meckes2019}.
The remaining directions $v_n$ are
still independent and uniformly distributed on their respective unit spheres.

\begin{lemma}[Conditional tail bound for projections]\label{lem:6}
Let $D_0=K-MN>0$. For $s\ge1$, consider the layers with indices at least $h$. From the $u$
directions in these layers, select $s$ distinct columns $u_1',\ldots,u_s'$ and take vectors
satisfying $\|\xi_i\|\le1$. If the column indices and the vectors $\xi_i$ are all
$\mathcal H_h$-measurable, then for any $x>0$,
\begin{equation}\label{eq:5.6}
\mathbb P\left\{\sum_{i=1}^s\langle u_i',\xi_i\rangle\ge x
       \,\middle|\,\mathcal H_h\right\}
\le \exp\left(-\frac{D_0x^2}{2s}\right).
\end{equation}
For a single unused direction $v_n$, the corresponding bound for one vector holds with $D_0$
replaced by $k$. See Appendix~\ref{app:C} for the proof.
\end{lemma}

First consider an auxiliary run that adds one layer per round, as in the proof of
Proposition~3 of \citet{liu2026}. For $0\le h<ML$, let
round $h+1$ use $F_{<h+1}$ to answer queries. The queries in that round are then
$\mathcal H_h$-measurable. If for every query and every unused column we have
$|\langle u_{nj},X\rangle|\le\theta\|z_h(X)\|$, then $w_t\le\theta$ and $\nu=0$. Moreover,
$N\theta\le\alpha/4$ ensures that the first two lines of \eqref{eq:5.3} hold. By \eqref{eq:5.6},
the probability that at least one projection violates the projection bound in at least one round
is at most
\begin{equation*}
2(ML)P(MN)\exp(-D_0\theta^2/2).
\end{equation*}
Since $\theta\asymp1/N$, to make this bound at most $\zeta/4$ it suffices to take $D_0$ to be a
sufficiently large constant multiple of $N^2\log(PN/\zeta)$. For fixed $P$ and $\zeta$, this
direct union bound introduces an extra factor of order $\log N$.

If we bound the total number of layers used in a segment, crossing the boundary requires at
least $L-R_0+1$ extra layers. Write $\tau=\log(2P/\zeta)$. For $s$ extra layers the
threshold in \eqref{eq:5.6} will be $x=s\theta$, giving an exponent $sD_0\theta^2/2$.
Since $\theta\asymp 1/N$, taking $D_0\asymp N^2\tau$ makes this exponent proportional
to $s\tau$. For a progress direction the threshold in \eqref{eq:5.3} is constant, so
$k\asymp N\tau$ gives an exponent proportional to $N\tau$. We therefore set
\begin{equation}\label{eq:5.7}
R_0=\lfloor L/2\rfloor,~~
K=MN+\lceil\Lambda N^2\tau\rceil,~~ k=\lceil\Lambda N\tau\rceil .
\end{equation}

\begin{proposition}[Lower bound for query rounds grouped into segments]\label{prop:4}
There is an absolute constant $\Lambda>0$ in \eqref{eq:5.7} with the following property.
Consider any randomized algorithm that makes at most $P$ queries per round and runs for at
most $MR_0$ rounds. Its output $\widehat Z$ satisfies
\begin{equation}\label{eq:5.8}
\mathbb P\!\left\{\|\nabla F_{1/(2\lambda)}(\widehat Z)\|>\delta\right\}
\ge1-\zeta .
\end{equation}
For the single-stage convex function $B_1$, the conclusion still holds if we set $M=1$ and $d=K$
and replace $F,\lambda,\delta$ in \eqref{eq:5.8} by $B_1,1,\delta_0$, respectively. The
probability is over the random directions and the algorithm's seed jointly. In both cases
$MR_0\ge MN/48$ and $d=O(N^2\tau)$.
\end{proposition}

\begin{proof}
The cutoff for each segment keeps $v_M$ hidden, while the finer cutoff along a fixed path lets
us apply the conditional projection bound in each round. We first bound the probability of
crossing the segment boundary for a prescribed sequence of layer counts. After excluding the
exceptional events, we reproduce the responses to the actual queries round by round.

\textbf{Fixing the initial history of each segment.} Use the same random seed for the actual run
and the auxiliary run. In segment $m$, the auxiliary run uses $F_{<h_+}$ to answer all queries.
Since the preceding segment used only directions with layer indices less than $h_-$, the
auxiliary history at the start of this segment is $\mathcal H_{h_-}$-measurable. At the start of
the first segment the history consists only of the private seed. This auxiliary history lets us
condition directly on $\mathcal H_{h_-}$ when analyzing each segment. We need not condition on
agreement of the responses in the preceding segments.

By the measurability conventions in Section~\ref{sec:1} and Appendix~\ref{app:B.2}, both the
responses from the truncated functions and the algorithm's decisions are measurable. We enforce
the limits on queries per round and on the total number of rounds for every history, including
histories that cannot arise in the actual run. If the algorithm stops early, we retain its output
and fill the remaining rounds with queries at the origin.

\textbf{Fixing the path before bounding the probability.} Computing $\nu$ involves comparisons
among unused directions. Conditioning on the values of $\nu$ actually chosen in previous rounds
may change the conditional distribution of the remaining directions. We therefore start from the
initial auxiliary history of the segment and prescribe a sequence of nonnegative integers
$\nu_1,\ldots,\nu_j$ such that
\begin{equation*}
0\le j<R_0,~~ \sum_{i=1}^j(1+\nu_i)\le L .
\end{equation*}
Set $h_0=h_-$ and $h_i=h_{i-1}+1+\nu_i$. In round $i$, use $F_{<h_i}$ to answer the queries. We
call the history obtained from this fixed sequence a node. Since the layer indices are specified
in advance, the next batch of queries at this node is $\mathcal H_h$-measurable, where $h=h_j$.

Temporarily drop the restriction on the length of the sequence. For any sum $s\ge1$, the number
of sequences of positive integers $(1+\nu_1,\ldots,1+\nu_j)$ with that sum is $2^{s-1}$.
Including the empty sequence gives at most $2^L$ nodes per segment.

\textbf{Projection bounds at the nodes and the output.} We check \eqref{eq:5.3} at every
query at every node. We also check it at the auxiliary output with $h=ML$. This is possible
because the last segment uses $F_{<ML}$, so the auxiliary output is $\mathcal H_{ML}$-measurable.

Fix one such point and one group, and condition on $\mathcal H_h$. For $z\ne0$, divide
the first two inequalities in \eqref{eq:5.3} by $\|z\|$. The sum of absolute projections
in the first is the maximum of at most $2^N$ signed sums, each involving at most $N$ columns.
Applying \eqref{eq:5.6} with $x=\alpha/4$ gives a failure probability at most
$2^N\exp(-D_0\alpha^2/(32N))$. For the other two inequalities, use the two-sided bounds at
thresholds $\alpha/\sqrt N$ and $1/32$, respectively, normalizing $Y_n$ in the last one.
A zero vector satisfies its inequalities automatically. Thus the probability of any failure
at this point in this group is at most
\begin{equation*}
(2^N+2N+2)\exp(-c_\alpha\Lambda N\tau)
\end{equation*}
for a constant $c_\alpha>0$ depending only on the fixed geometry. There are at most
$M(M2^LP+1)$ pairs of points and groups. Since $M\le N$, $L\le N$ and
$\tau\ge\log(2P)$, the logarithm of the full prefactor is $O(N\tau)$. A union bound therefore
bounds the probability of any violation of \eqref{eq:5.3} by $e^{-\tau}$ for all sufficiently
large $\Lambda$.

\textbf{Probability bound for extra layers.} Fix a node and use its next batch of queries to
define $w_t$. For $s\ge1$, let
\begin{equation*}
\mathcal B(h,s)=\left\{\sum_{t=0}^{s-1}w_t\ge s\theta\right\},
~~ \mathcal B(h,0)=\Omega ,
\end{equation*}
where $\Omega$ is the entire sample space. We suppress the path specifying the node in this
notation. By \eqref{eq:5.4}, if the current round adds $s$ extra layers, then $\mathcal B(h,s)$
must occur. Choosing $\nu$ may require information about later layers, but the necessary event
$\mathcal B(h,s)$ depends only on directions with layer indices below $h+s$ and therefore
belongs to $\mathcal H_{h+s}$.

In each nonempty layer, maximizing over the column index, query point, and sign involves at most
$16\cdot P\cdot2=32P$ choices. Fix these choices and use the signed normalized residuals
(zero for a zero residual) as the vectors $\xi_i$ in \eqref{eq:5.6}. Columns from different
layers are distinct. Taking $x=s\theta$ and summing over the choices gives, for any fixed
$\beta\ge1$ and sufficiently large $\Lambda$ depending on $\beta$,
\begin{equation}\label{eq:5.9}
\begin{aligned}
\mathbb P\bigl(\mathcal B(h,s)\mid\mathcal H_h\bigr)
&\le(32P)^s\exp(-sD_0\theta^2/2)\\
&\le\exp(-\beta s\tau).
\end{aligned}
\end{equation}
Indeed, $D_0\theta^2\ge\Lambda\alpha^2\tau/64$ while $\log(32P)=O(\tau)$. If only $0<r<s$
layers are nonempty, the threshold remains $s\theta$ and the exponent in \eqref{eq:5.6}
becomes $-D_0s^2\theta^2/(2r)$, which only improves the bound. If all layers are empty and
$s\ge1$, the event is impossible.

Along a fixed path, the necessary event for round $i$, namely $\mathcal B(h_{i-1},\nu_i)$,
belongs to $\mathcal H_{h_i}$ because $h_{i-1}+\nu_i=h_i-1$. Thus the information at the next
node already determines the necessary events at all preceding steps. Taking successive
conditional expectations gives
\begin{equation}\label{eq:5.10}
\mathbb P\left(\bigcap_{i=1}^j\mathcal B(h_{i-1},\nu_i)
       \,\middle|\,\mathcal H_{h_-}\right)
\le\exp\left(-\beta\tau\sum_{i=1}^j\nu_i\right).
\end{equation}

\textbf{Probability of crossing the segment boundary.} For the fixed node above and a nonnegative
integer $s$, consider the event
\begin{equation*}
\left(\bigcap_{i=1}^j\mathcal B(h_{i-1},\nu_i)\right)
\cap\mathcal B(h,s),~~ h=h_j .
\end{equation*}
Each term uses the queries generated by the corresponding fixed prefix. If the numbers of extra
layers selected at these nodes by the rule in Section~\ref{sec:5.1} are $\nu_1,\ldots,\nu_j,s$,
respectively, then by \eqref{eq:5.4} the intersection above must occur.

Take the union of these intersections over all segments, all fixed nodes, and all $s\ge h_+-h$.
Denote this union by $\mathcal E_{\mathrm{out}}$. With $s$ extra layers, the next round would
cross the segment boundary exactly when $h+s+1>h_+$, or equivalently $s\ge h_+-h$. Since
$h=h_-+j+\sum_{i=1}^j\nu_i$,
\begin{equation*}
\sum_{i=1}^j\nu_i+s\ge L-j\ge L-R_0+1 .
\end{equation*}
This includes the case $h=h_+$ and $s=0$. In this case the first $j$ rounds have already used all
$L$ layers, and the probability bound comes entirely from the extra layers used in those rounds.

The first $j$ events are $\mathcal H_h$-measurable. Apply \eqref{eq:5.9} to the last event
and then \eqref{eq:5.10} to the preceding ones. Summing the geometric series over
$s\ge h_+-h$ and taking a union bound over the nodes gives
\begin{equation*}
\mathbb P(\mathcal E_{\mathrm{out}})
\le M\,2^L\,\frac{\exp(-\beta\tau(L-R_0+1))}{1-e^{-\beta\tau}} .
\end{equation*}
Since $M\le N\le16L$ and $\tau\ge\log 2$, the logarithm of $M2^L$ is $O(L\tau)$.
Also $L-R_0+1\ge L/2$ and the denominator is at least $1/2$. We can therefore fix an
absolute $\beta$ large enough to make this bound at most $e^{-\tau}$. Now fix $\Lambda$
large enough for both \eqref{eq:5.9} and the projection bounds at the nodes and the output.
The union of these two exceptional events has probability at most $2e^{-\tau}\le\zeta$.

\textbf{Reproducing all responses.} Outside these two exceptional events, we proceed by
induction over the segments. Suppose the actual and auxiliary histories agree at the start
of the current segment. Assume that the path selected by the rule in Section~\ref{sec:5.1}
has reproduced all responses in the first $j<R_0$ rounds of this segment and that
$h_j\le h_+$. Then $(\nu_1,\ldots,\nu_j)$ corresponds to one of the
enumerated nodes. The actual run, the auxiliary run for the entire segment, and the truncated run
along the fixed path share the same random seed and have identical histories. Their next batch of
queries is therefore exactly the batch at this node.

For this batch, choose $\nu_{j+1}$ according to the rule in Section~\ref{sec:5.1}. If
$h_j+\nu_{j+1}\ge h_+$, then by the first inequality in \eqref{eq:5.4} all the necessary
conditions along this path hold. Thus $\mathcal E_{\mathrm{out}}$ occurs, a contradiction. Hence
$b=h_j+\nu_{j+1}<h_+$. By \eqref{eq:5.3} and Lemma~\ref{lem:5}, $F_{<b+1}$, $F_{<h_+}$, and $F$
give identical responses, advancing the induction by one round. Both runs begin the first segment
with the same empty history. At the end of each segment the actual and auxiliary histories agree,
so for the next segment we need only enumerate the paths anew from its initial auxiliary history.

\textbf{Checking the final output.} The actual and auxiliary outputs now agree.
Let $\widetilde Y_M$ be the last block of the auxiliary output. Since $\ell(v_M)=ML$,
the last line of \eqref{eq:5.3} gives
$|\langle v_M,\widetilde Y_M\rangle|\le\|\widetilde Y_M\|/32$. This is incompatible with
\eqref{eq:4.11}, which proves \eqref{eq:5.8}.

For $B_1$, we use one segment and omit the conditions involving $v_n$. At the auxiliary
output $\widetilde X$, the second line of \eqref{eq:5.3} with $h=L$ gives
\begin{equation*}
\sqrt N|\langle u_{1j},\widetilde X\rangle|
=\sqrt N|\langle u_{1j},z_L(\widetilde X)\rangle|
\le\alpha\|z_L(\widetilde X)\|\le\alpha\|\widetilde X\|~~(j>L).
\end{equation*}
If the envelope gradient had norm at most $\delta_0$, Lemma~\ref{lem:3} would give
$\|\widetilde X\|<34$. Since $34\alpha<4+1/8$, only the first $L\le N/8$ columns could
meet the projection requirement of that lemma, whereas more than $7N/8$ are required.

Finally, $R_0\ge L/3$ and $L\ge N/16$, so $MR_0\ge MN/48$. By $M\le N$ and \eqref{eq:5.7}, the
total dimension is at most $K+Mk=O(N^2\tau)$.
\end{proof}

The distinction from the direct union bound is that crossing a segment boundary requires
at least $L/2$ extra layers. The resulting exponential decay in $L\tau$ offsets the count
of $2^L$ nodes per segment. This replaces $\log(PN/\zeta)$ by $\log(2P/\zeta)$ in the
dimension bound.

\subsection{Restoring the original parameters and deriving the dimension threshold}\label{sec:5.4}

\begin{proof}[Proof of Theorem~\ref{thm:3}]
We first match the stationarity threshold. The Lipschitz and gap bounds will then determine
how many columns and stages we can use. Let $H$ have weak convexity parameter $\lambda$ and
gradient threshold $\gamma$ as in Proposition~\ref{prop:4}. For $F$ we use $\lambda$ from
Lemma~\ref{lem:4} and $\gamma=\delta$. For $B_1$ we take $\lambda=1$ and $\gamma=\delta_0$.
Set
\begin{equation}\label{eq:5.11}
Z=\frac{\rho\gamma}{\lambda\varepsilon}x,~~
f(x)=\frac{\lambda\varepsilon^2}{\rho\gamma^2}H(Z).
\end{equation}
Under this scaling, $\lambda\|Z\|^2$ becomes $\rho\|x\|^2$. Thus $f$ is $\rho$-weakly
convex. The same substitution in the definition of the subdifferential and in the proximal
problem gives
\begin{equation*}
\partial f(x)=\frac{\varepsilon}{\gamma}\partial H(Z),~~
\nabla f_{1/(2\rho)}(x)=\frac{\varepsilon}{\gamma}\nabla H_{1/(2\lambda)}(Z).
\end{equation*}
Thus one complete query to $H$ simulates one to $f$ in the same round, and an envelope
gradient norm above $\gamma$ for $H$ gives a norm above $\varepsilon$ for $f$.

\textbf{Several stages.} For $H=F$, Lemma~\ref{lem:4} gives
\begin{equation*}
\operatorname{Lip}(f)\le\frac{\varepsilon}{\delta}C_F\sqrt N,~~
f(0)-\inf f\le\frac{\lambda\varepsilon^2}{\rho\delta^2}\,4M .
\end{equation*}
Hence the two bounds defining $\mathcal F_d(G,\rho,\Delta)$ hold whenever
\begin{equation}\label{eq:5.12}
N\le\frac{\delta^2}{C_F^2}\kappa^2,~~
M\le\frac{\delta^2}{4\lambda}A .
\end{equation}
Let $a$ be the smaller of the two coefficients in \eqref{eq:5.12}. Using this common
coefficient lets us enforce $M\le N$ directly from $A\le\kappa^2$. For $A\ge A_1=16/a$,
take
\begin{equation*}
N=\lfloor a\kappa^2\rfloor,~~ M=\lfloor aA\rfloor .
\end{equation*}
Both quantities before rounding are at least $16$. Hence $N\ge16$, $1\le M\le N$,
and $MN=\Theta(A\kappa^2)$.

\textbf{One stage.} Set $A_0=16/\delta_0^2$. Since $\delta<\delta_0$ and $C_F\ge1$, we
have $A_0<A_1$. For $A_0\le A<A_1$, take $H=B_1$, $M=1$, and
$N=\lfloor\delta_0^2\kappa^2\rfloor$. As $\kappa^2\ge A$, we have $N\ge16$. The
$\sqrt N$-Lipschitz bound and $B_1(0)-\inf B_1<1$ give
\begin{equation*}
\operatorname{Lip}(f)\le\frac{\varepsilon\sqrt N}{\delta_0}\le G,~~
f(0)-\inf f\le\frac{\varepsilon^2}{\rho\delta_0^2}\le\Delta .
\end{equation*}
Here $MN=\Theta(\kappa^2)=\Theta(A\kappa^2)$ because $A$ lies between two absolute constants.

In both cases, Proposition~\ref{prop:4} gives dimension $O(N^2\tau)=O(\kappa^4\log(2P/\zeta))$
and a round budget $MR_0=\Omega(MN)=\Omega(A\kappa^2)$. Choose a common absolute $c_*>0$
such that $MR_0\ge c_*A\kappa^2$ in both cases. For any algorithm within this budget,
apply \eqref{eq:5.11} to its queries and output. Proposition~\ref{prop:4} gives failure
probability at least $1-\zeta$ over the directions and the private seed jointly. Averaging
over the directions yields a fixed instance on which the probability of failure over the
seed alone is at least $1-\zeta$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:1}]
Fix $0<c\le c_*$ and $p\in(1/2,1)$. Take $\zeta=1/2$ in Theorem~\ref{thm:3}. In the dimension $d$
given by \eqref{eq:5.1}, every algorithm running for at most $\lfloor cA\kappa^2\rfloor$ rounds
has success probability at most $1/2<p$ on some fixed instance. Hence
\begin{equation*}
T_p(d,P)>\lfloor cA\kappa^2\rfloor,~~
d_*(\kappa,A,P)\le d\le C_*\kappa^4\log(4P).
\end{equation*}
Since $\log(4P)\le2\log(2P)$, the preceding bound and Corollary~\ref{cor:1} together imply
that for sufficiently large $\kappa$ and $P$, uniformly over $A_0\le A\le\kappa^2$,
\begin{equation*}
d_*(\kappa,A,P)=\Theta_{c,p}\!\left(\kappa^4\log(2P)\right).\qedhere
\end{equation*}
\end{proof}

Return to the example with $P=\lceil\log\kappa\rceil$ and $A=\kappa^2$. In dimension
$\lceil\kappa^4\rceil$, \eqref{eq:3.2} gives an algorithm that uses $o(\kappa^4)$ rounds.
Increasing the dimension to a sufficiently large constant multiple of $\kappa^4\log\log\kappa$
forces every algorithm to use $\Omega(\kappa^4)$ rounds in the worst case.

\section{Conclusion}\label{sec:6}

The same serial benchmark can arise in two ways. Each local search may be harder, or more such
searches may be needed. For a fixed, sufficiently large query budget per round and the range of
initial objective gaps studied here, the first factor determines the order of the dimension
threshold. In our hard instances, auxiliary variables record progress. As the search point moves
to the next group of directions, it no longer needs to retain its projections onto earlier
groups.

Both the orthogonal directions used at each stage and the variables that record progress still
require space. The progress variables also affect the Lipschitz constant of the function.
Our analysis leaves the dimension threshold undetermined for $A>\kappa^2$. One concrete
problem is to prove or rule out a lower bound of $\Omega(A\kappa^2)$ rounds in
$O(\kappa^4\log(2P))$ dimensions when $A=\kappa^2\log\kappa$.

\section*{Use of generative AI}

The authors used OpenAI GPT-6 (Codex) to assist with mathematical derivations, literature searches, proof verification, manuscript preparation, and English translation. The authors reviewed the manuscript and take full responsibility for its content.

\clearpage
\appendix
\section{Proof of Lemma~\ref{lem:1}}\label{app:A}

For $w\in C$, take any $b\in\partial q_x(w)=\partial f(x+w)+2\rho w$. Since $f$ is $G$-Lipschitz,
$\|b\|\le L$. Let
\begin{equation*}
a(w,b)=q_x(w)-q_x(0)+B_0-\langle b,w\rangle .
\end{equation*}
The Lipschitz bound for $q_x$ on $C$ gives $0\le a(w,b)\le4LS$. Applying the supporting
hyperplane inequality for $q_x$ at $w$ to $\pi(v)$ and noting that equality holds when
$w=\pi(v)$, we obtain
\begin{equation*}
F(v)=q_x(0)-B_0+
\sup_{w\in C,\,b\in\partial q_x(w)}
\{\langle b,v\rangle+a(w,b)t(v)\}.
\end{equation*}
Since $a(w,b)\ge0$ and $t$ is convex and $1/S$-Lipschitz, each function in the supremum is convex
with Lipschitz constant at most $L+4LS/S=H$. Thus $F$ also has both properties.

By \eqref{eq:3.4},
\begin{equation*}
F(v)-q_x(\pi(v))
=(t(v)-1)\bigl(q_x(\pi(v))-q_x(0)+B_0\bigr)\ge0,
\end{equation*}
where the second factor is at least $B_0-LS=LS$. When $v\in C$, we have $t(v)=1$ and $\pi(v)=v$,
so $F(v)=q_x(v)$. Together with $\pi(v)\in C$, this gives $\min_{\mathbb R^d}F=\min_C q_x=m_x$.

Finally, take $w=\pi(v)$ and the vector $b$ specified in the lemma. The corresponding function
attains the above supremum at $v$, and $\zeta(v)\in\partial t(v)$, so
$b+a(w,b)\zeta(v)\in\partial F(v)$. For fixed $f$, the map $x\mapsto\partial f(x)$ has a closed
graph and its values all lie in the same compact ball. It is therefore Borel measurable (see
Appendix~\ref{app:B.2} for the closed graph argument). The element of minimum norm in a nonempty
compact convex set depends continuously on the set in the Hausdorff
metric~\citep[Proposition~4.9 and Example~4.13]{rockafellar1998}. Hence the chosen
$g_F$ is measurable.\hfill$\square$

\section{Proof of Lemma~\ref{lem:4} and measurability of query responses}\label{app:B}

We sometimes use only a prefix of each group of directions to compute query responses. To cover
all such cases, we allow the first $n_m$ columns of each group to be retained, where
$0\le n_m\le N$. In \eqref{eq:4.3} and among the affine branches of group $m$, retain only terms
with $j\le n_m$. Sum only over these indices in \eqref{eq:4.7} as well. When $n_m=0$, the group
does not enter the maximum over the affine branches, and $s_m=0$. The denominator in the sums for
the other groups remains $N$. For any omitted $v_m$, we may also set both $p_m$ and $\phi(t_m)$
to zero. We always retain $p_0=1$ and all radial penalties. The derivative bounds below hold for
every fixed choice of directions to retain. The truncated function still satisfies the upper
bound on the initial objective gap in \eqref{eq:4.9}, since its value at the origin is less than
$1$ and its value everywhere is at least $-2M-16\eta M$.

\subsection{Derivative bounds and weak convexity}\label{app:B.1}

Each smooth term is locally $C^{1,1}$. The bounds on second derivatives below hold almost
everywhere, and all matrix norms are operator norms. Since the gradients are locally Lipschitz,
their weak derivatives agree almost everywhere with their classical
derivatives~\citep[Sections~5.8.2--5.8.3]{evans2010}. Convolution with a nonnegative
smooth mollifier of integral one preserves the uniform Hessian bound, since weak derivatives
commute with mollification~\citep[Section~5.3.1]{evans2010}. Applying the gradient difference
bound for smooth functions along an arbitrary line segment and then letting the convolution scale
tend to zero gives a global Lipschitz bound on the gradient with the same constant.

\textbf{Local functions at each stage.} We have $0\le q'\le3/2$ and $|q''|\le6$. For a
radial function $h(\|x\|)$, the radial and tangential Hessian eigenvalues away from the
origin are $h''(\|x\|)$ and $h'(\|x\|)/\|x\|$. The two cutoffs and the penalty $\mathcal R$
are constant near the origin and have bounded first and second derivatives. The product
rule gives $\|\nabla p_m\|\le (3/2)/4+3/2<2$ and $\|\nabla^2p_m\|=O(1)$. The function
$\phi$ and its first two derivatives are also bounded by absolute constants.

Write $b_m=(s_m-1/8)_+^2$ and $z_{mj}=(\sqrt N\langle u_{mj},X\rangle-1/8)/4$. Then
\begin{equation*}
\nabla s_m=\frac1{4\sqrt N}\sum_j q'(z_{mj})u_{mj},~~
\nabla^2s_m=\frac1{16}\sum_j q''(z_{mj})u_{mj}u_{mj}^{\mathsf T}.
\end{equation*}
The squared norms add in the first sum, and the second sum is diagonal in the orthogonal
directions. Thus both derivatives have norm $O(1)$, even for a truncated group. Since
$0\le s_m\le1$, we obtain $\|\nabla b_m\|=O(\sqrt{b_m})$ and $\|\nabla^2 b_m\|=O(1)$.

\textbf{Terms involving the shared variable.} Write $\Psi$ in \eqref{eq:4.8} as $T+V$, where
\begin{equation*}
T=\chi_X(r)T_0,~~ T_0=\sum_m b_m(X)\phi(t_m),
~~ V=\sum_{m=1}^{M-1}p_{m+1}\phi(t_m).
\end{equation*}
Each summand $b_m\phi(t_m)$ has gradient of norm $O(\sqrt{b_m})$ and Hessian of norm
$O(1)$. The summands act on mutually orthogonal subspaces, since group $m$ uses only its
retained columns and the block $Y_m$. Thus the squared gradient norms add, while the Hessian
norm is the maximum of the block norms. For $r\le128$, \eqref{eq:4.10} gives
\begin{equation*}
|T_0|+\|\nabla T_0\|^2=O\!\left(\sum_m b_m\right)=O(1),~~
\|\nabla^2T_0\|=O(1).
\end{equation*}
The product rule and the support of $\chi_X$ now give uniform bounds on
$\|\nabla T\|$ and $\|\nabla^2T\|$. In particular, $\nabla_X\Psi=\nabla_X T$ admits an
absolute bound $C_X$ independent of the coupling strength.

\textbf{Terms linking adjacent stages.} Each summand of $V$ involves only $Y_m,Y_{m+1}$
and has bounded gradient and Hessian. Within each of the sums over odd and even indices,
the blocks are disjoint. Consequently $\|\nabla V\|=O(\sqrt M)$ and $\|\nabla^2V\|=O(1)$.

\textbf{Combining the branches.} In each branch of $F$, the convex part depending only on
$X$ is $0,W,D$, or $l_{mj}$, with Lipschitz constant at most $\sqrt N$. Up to a constant,
the smooth part is
\begin{equation*}
\sum_m\bigl[\gamma_m p_m+\mathcal R(r_m)\bigr]-\eta(T+V),~~ -4\le\gamma_m\le-1.
\end{equation*}
The Hessian of $\sum_m[\gamma_m p_m+\mathcal R(r_m)]$ is block diagonal, with one block for
each $Y_m$. The estimates above therefore bound the gradient of the smooth part by $O(\sqrt M)$
and its Hessian by $O(1)$, uniformly for $0<\eta\le\delta_0$.
It follows that one absolute $\lambda\ge1$ makes every branch $\lambda$-weakly convex.
Since $M\le N$, each branch is $C_F\sqrt N$-Lipschitz for an absolute $C_F\ge1$.
Taking the maximum preserves both bounds. Together with the gap estimate in the main text,
this proves Lemma~\ref{lem:4}.\hfill$\square$

\subsection{Measurability of query responses}\label{app:B.2}

For a fixed set of retained indices, let $\xi$ denote the retained orthonormal frame and unit
vectors, and let $F_\xi$ be the corresponding function. We first show that
$(\xi,Z)\mapsto F_\xi(Z)$ is jointly continuous. We need only consider the regularized support
function that depends on the frame. Suppose that $\xi_i\to\xi$ and $X_i\to X$. If $e_i$ maximizes
the expression defining $W_{\xi_i}(X_i)$, then by compactness of the unit ball and continuity of
the constraints in \eqref{eq:4.3}, every cluster point of the sequence of maximizers belongs to
$E_\xi$. Thus $\limsup_i W_{\xi_i}(X_i)\le W_\xi(X)$. Conversely, let the maximizer in the
definition of $W_\xi(X)$ be $e$. For any $0<\tau<1$, the vector $(1-\tau)e$ satisfies all the
constraints strictly, so for sufficiently large $i$ it also belongs to $E_{\xi_i}$. Using this
vector to bound the lower limit and then letting $\tau\downarrow0$ gives the reverse inequality.
This argument also applies to the single-stage function in \eqref{eq:4.4} and its truncated
versions.

If $(\xi_i,Z_i,g_i)\to(\xi,Z,g)$ and $g_i\in\partial F_{\xi_i}(Z_i)$, then for every $U$ we have
\begin{equation*}
F_{\xi_i}(U)\ge F_{\xi_i}(Z_i)+\langle g_i,U-Z_i\rangle
                  -\frac{\lambda}{2}\|U-Z_i\|^2 .
\end{equation*}
Taking the limit pointwise gives $g\in\partial F_\xi(Z)$. Thus the complete subdifferential has a
closed graph. Its values are nonempty compact sets, and the uniform Lipschitz bound places them
all in the same compact ball. Hence for any closed set $H$, the condition
$\partial F_\xi(Z)\cap H\ne\varnothing$ defines a closed set of parameter pairs $(\xi,Z)$. Every
open set is a countable union of closed sets, so the event that the subdifferential intersects a
given open set is measurable. Taking complements also shows that the event that the
subdifferential is contained in a given open set is measurable. These two classes of events
generate the Borel $\sigma$-algebra induced by the Hausdorff metric on the space of
compact sets~\citep[Section~4.F]{kechris1995}. Thus
the complete subdifferential returned by a query is jointly Borel measurable as a map into this
space.

Finally, the minimizer of $F_\xi(U)+\lambda\|U-Z\|^2$, denoted by $U_\xi(Z)$, is unique. The
inclusion $2\lambda(Z-U_\xi(Z))\in\partial F_\xi(U_\xi(Z))$ gives a uniform bound on the
displacement. If the parameter pair and the input converge, joint continuity of the objective
implies that every convergent subsequence of the corresponding proximal points converges to the
unique minimizer of the limiting problem. Thus the proximal point and the envelope gradient are
both jointly continuous. If the algorithm selects points by measurable rules, the complete query
responses and the event that the final output meets the stationarity criterion are measurable.
For $B_1$ and its truncated versions, taking $\lambda=1$ gives the same measurability
conclusions.

\Needspace{8\baselineskip}
\section{Proof of Lemma~\ref{lem:6}}\label{app:C}

We first recall the single-direction estimate used in the proof of Lemma~C.1
of \citet{liuwu2026}. If $u$ is uniformly distributed on the unit sphere in a
$D$-dimensional Euclidean space and
$\|w\|\le1$, then for every real $t$,
\begin{equation*}
\mathbb E\exp(t\langle u,w\rangle)\le \exp(t^2/(2D)).
\end{equation*}
Indeed, the odd moments vanish. Let $g$ be a standard Gaussian vector. Then $g/\|g\|$ and $\|g\|$
are independent. Dividing the even moments of $\langle g,w\rangle$ by the corresponding moments
of $\|g\|$ gives the spherical moment formula~\citep[Proposition~2.5]{meckes2019}
\begin{equation*}
\mathbb E\langle u,w\rangle^{2j}
=\frac{(2j-1)!!\,\|w\|^{2j}}{D(D+2)\cdots(D+2j-2)}
\le\frac{(2j-1)!!}{D^j}.
\end{equation*}
Summing the power series gives the stated bound on the moment generating function.

Conditional on $\mathcal H_h$, reveal the selected $s$ columns one at a time. Even conditional on
the first $i-1$ columns, column $i$ remains uniformly distributed on the unit sphere of the
remaining subspace. This subspace has dimension at least $D_0$, and the projection of $\xi_i$
onto it has length at most one. Taking successive conditional expectations gives
\begin{equation*}
\mathbb E\left[\exp\left(t\sum_{i=1}^s\langle u_i',\xi_i\rangle\right)
          \,\middle|\,\mathcal H_h\right]
\le\exp\left(\frac{st^2}{2D_0}\right).
\end{equation*}
Applying Markov's inequality to the exponential and setting $t=D_0 x/s$ gives \eqref{eq:5.6}. For
$v_n$, apply the bound on the moment generating function directly to the unit sphere in $k$
dimensions.\hfill$\square$


\begin{thebibliography}{30}
\providecommand{\natexlab}[1]{#1}
\providecommand{\url}[1]{\texttt{#1}}
\providecommand{\urlprefix}{URL }

\bibitem[{Allen-Zhu(2018)}]{allenzhu2018}
Allen-Zhu Z (2018) How to make the gradients small stochastically: Even faster
  convex and nonconvex {SGD}. \emph{Adv. Neural Inform. Process. Syst.},
  \href{https://proceedings.neurips.cc/paper_files/paper/2018/hash/996a7fa078cc36c46d02f9af3bef918b-Abstract.html}{volume~31}.

\bibitem[{Allen-Zhu \protect\BIBand{} Orecchia(2017)}]{allenzhu2017}
Allen-Zhu Z, Orecchia L (2017) Linear coupling: An ultimate unification of
  gradient and mirror descent. \emph{Proc. 8th Innovations Theoret. Comput.
  Sci. Conf.}, volume~67 of \emph{LIPIcs}, 3:1--3:22,
  \urlprefix\url{https://doi.org/10.4230/LIPIcs.ITCS.2017.3}.

\bibitem[{Balkanski \protect\BIBand{} Singer(2018)}]{balkanski2018}
Balkanski E, Singer Y (2018) Parallelization does not accelerate convex
  optimization: Adaptivity lower bounds for non-smooth convex minimization.
  \href{https://arxiv.org/abs/1808.03880}{arXiv:1808.03880}.

\bibitem[{Beck(2017)}]{beck2017}
Beck A (2017) \emph{First-Order Methods in Optimization} (Philadelphia: SIAM),
  \urlprefix\url{https://doi.org/10.1137/1.9781611974997}.

\bibitem[{Bubeck(2015)}]{bubeck2015}
Bubeck S (2015) Convex optimization: Algorithms and complexity. \emph{Found.
  Trends Mach. Learn.} 8(3--4):231--357,
  \urlprefix\url{https://doi.org/10.1561/2200000050}.

\bibitem[{Bubeck et~al.(2019)Bubeck, Jiang, Lee, Li, \protect\BIBand{}
  Sidford}]{bubeck2019}
Bubeck S, Jiang Q, Lee YT, Li Y, Sidford A (2019) Complexity of highly parallel
  non-smooth convex optimization. \emph{Adv. Neural Inform. Process. Syst.},
  \href{https://proceedings.neurips.cc/paper_files/paper/2019/hash/3c0cd9bcd0686e8bc0a9047eae120cc5-Abstract.html}{volume~32}.

\bibitem[{Carmon et~al.(2020)Carmon, Duchi, Hinder, \protect\BIBand{}
  Sidford}]{carmon2020}
Carmon Y, Duchi JC, Hinder O, Sidford A (2020) Lower bounds for finding
  stationary points {I}. \emph{Math. Program.} 184:71--120,
  \urlprefix\url{https://doi.org/10.1007/s10107-019-01406-y}.

\bibitem[{Carmon et~al.(2023)Carmon, Jambulapati, Jin, Lee, Liu, Sidford,
  \protect\BIBand{} Tian}]{carmon2023}
Carmon Y, Jambulapati A, Jin Y, Lee YT, Liu D, Sidford A, Tian K (2023)
  {ReSQueing} parallel and private stochastic convex optimization. \emph{Proc.
  64th IEEE Sympos. Foundations Comput. Sci.}, 2031--2058,
  \urlprefix\url{https://arxiv.org/abs/2301.00457}.

\bibitem[{Davis \protect\BIBand{}
  Drusvyatskiy(2018{\natexlab{a}})}]{davis2018complexity}
Davis D, Drusvyatskiy D (2018{\natexlab{a}}) Complexity of finding
  near-stationary points of convex functions stochastically. \href{https://arxiv.org/abs/1802.08556}{arXiv:1802.08556}.

\bibitem[{Davis \protect\BIBand{}
  Drusvyatskiy(2018{\natexlab{b}})}]{davis2018stochastic}
Davis D, Drusvyatskiy D (2018{\natexlab{b}}) Stochastic subgradient method
  converges at the rate {$O(k^{-1/4})$} on weakly convex functions.
  \href{https://arxiv.org/abs/1802.02988}{arXiv:1802.02988}.

\bibitem[{Davis \protect\BIBand{} Drusvyatskiy(2019)}]{davis2019model}
Davis D, Drusvyatskiy D (2019) Stochastic model-based minimization of weakly
  convex functions. \emph{SIAM J. Optim.} 29(1):207--239,
  \urlprefix\url{https://doi.org/10.1137/18M1178244}.

\bibitem[{Davis \protect\BIBand{} Grimmer(2019)}]{davisgrimmer2019}
Davis D, Grimmer B (2019) Proximally guided stochastic subgradient method for
  nonsmooth, nonconvex problems. \emph{SIAM J. Optim.} 29(3):1908--1930,
  \urlprefix\url{https://doi.org/10.1137/17M1151031}.

\bibitem[{Diakonikolas \protect\BIBand{} Guzm{\'a}n(2020)}]{diakonikolas2020}
Diakonikolas J, Guzm{\'a}n C (2020) Lower bounds for parallel and randomized
  convex optimization. \emph{J. Mach. Learn. Res.} 21(5):1--31,
  \urlprefix\url{https://www.jmlr.org/papers/v21/19-771.html}.

\bibitem[{Duchi et~al.(2012)Duchi, Bartlett, \protect\BIBand{}
  Wainwright}]{duchi2012}
Duchi JC, Bartlett PL, Wainwright MJ (2012) Randomized smoothing for stochastic
  optimization. \emph{SIAM J. Optim.} 22(2):674--701,
  \urlprefix\url{https://doi.org/10.1137/110831659}.

\bibitem[{Evans(2010)}]{evans2010}
Evans LC (2010) \emph{Partial Differential Equations} (Providence, RI: American
  Mathematical Society), 2nd edition.

\bibitem[{Fokkema et~al.(2024)Fokkema, van~der Hoeven, Lattimore,
  \protect\BIBand{} Mayo}]{fokkema2024}
Fokkema H, van~der Hoeven D, Lattimore T, Mayo JJ (2024) Online {Newton} method
  for bandit convex optimisation. \href{https://arxiv.org/abs/2406.06506}{arXiv:2406.06506}.

\bibitem[{Jambulapati et~al.(2024)Jambulapati, Sidford, \protect\BIBand{}
  Tian}]{jambulapati2024}
Jambulapati A, Sidford A, Tian K (2024) Closing the computational-query depth
  gap in parallel stochastic convex optimization. \emph{Proc. 37th Conf.
  Learning Theory}, volume 247 of \emph{PMLR}, 2608--2643,
  \urlprefix\url{https://proceedings.mlr.press/v247/jambulapati24b.html}.

\bibitem[{Kechris(1995)}]{kechris1995}
Kechris AS (1995) \emph{Classical Descriptive Set Theory} (New York: Springer),
  \urlprefix\url{https://doi.org/10.1007/978-1-4612-4190-4}.

\bibitem[{Lacoste-Julien et~al.(2012)Lacoste-Julien, Schmidt, \protect\BIBand{}
  Bach}]{lacoste2012}
Lacoste-Julien S, Schmidt M, Bach F (2012) A simpler approach to obtaining an
  {$O(1/t)$} convergence rate for the projected stochastic subgradient method.
  \href{https://arxiv.org/abs/1212.2002}{arXiv:1212.2002}.

\bibitem[{Li \protect\BIBand{} Pan(2026)}]{li2026}
Li J, Pan S (2026) Optimal oracle complexity for weakly convex optimization.
  \href{https://arxiv.org/abs/2608.03246v3}{arXiv:2608.03246v3}.

\bibitem[{Liu(2026)}]{liu2026}
Liu K (2026) Randomized parallel complexity of weakly convex optimization.
  \href{https://arxiv.org/abs/2611.07675}{arXiv:2611.07675}.

\bibitem[{Liu \protect\BIBand{} Wu(2026)}]{liuwu2026}
Liu K, Wu Q (2026) Large initial gaps in weakly convex optimization.
  \href{https://arxiv.org/abs/2612.06342}{arXiv:2612.06342}.

\bibitem[{Meckes(2019)}]{meckes2019}
Meckes ES (2019) \emph{The Random Matrix Theory of the Classical Compact
  Groups} (Cambridge, UK: Cambridge University Press),
  \urlprefix\url{https://doi.org/10.1017/9781108303453}.

\bibitem[{Moreau(1965)}]{moreau1965}
Moreau JJ (1965) Proximit{\'e} et dualit{\'e} dans un espace hilbertien.
  \emph{Bull. Soc. Math. France} 93:273--299,
  \urlprefix\url{https://doi.org/10.24033/bsmf.1625}.

\bibitem[{Nemirovski(1994)}]{nemirovski1994}
Nemirovski A (1994) On parallel complexity of nonsmooth convex optimization.
  \emph{J. Complexity} 10(4):451--463,
  \urlprefix\url{https://doi.org/10.1006/jcom.1994.1025}.

\bibitem[{Nie et~al.(2026)Nie, Shyam, \protect\BIBand{} Bullins}]{nie2026}
Nie Z, Shyam A, Bullins B (2026) Bias-reduced and parallel heavy-tailed
  stochastic convex optimization in {$\ell_p$} geometries. \href{https://arxiv.org/abs/2611.21844}{arXiv:2611.21844}.

\bibitem[{Peng \protect\BIBand{} Wu(2026)}]{peng2026}
Peng Q, Wu P (2026) The query depth of parallel convex minimization on the
  {Euclidean} ball. Hexagon 2612.06092v2, December 22,
  \urlprefix\url{https://hexagonmath.org/pdf/2612.06092v2}.

\bibitem[{Rockafellar \protect\BIBand{} Wets(1998)}]{rockafellar1998}
Rockafellar RT, Wets RJB (1998) \emph{Variational Analysis} (Berlin: Springer),
  \urlprefix\url{https://doi.org/10.1007/978-3-642-02431-3}.

\bibitem[{Vial(1983)}]{vial1983}
Vial JP (1983) Strong and weak convexity of sets and functions. \emph{Math.
  Oper. Res.} 8(2):231--259,
  \urlprefix\url{https://doi.org/10.1287/moor.8.2.231}.

\bibitem[{Woodworth \protect\BIBand{} Srebro(2016)}]{woodworth2016}
Woodworth BE, Srebro N (2016) Tight complexity bounds for optimizing composite
  objectives. \emph{Adv. Neural Inform. Process. Syst.}, volume~29,
  \urlprefix\url{https://arxiv.org/abs/1605.08003}.

\end{thebibliography}
\end{document}